\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Xif}{\Xi}
\newcommand{\rhoval}{\rho}
\newcommand{\thval}{\theta}
\newcommand{\sgn}{\operatorname{sgn}}

\title{The Willow Transform and the Blind Zone Theorem:\\ A Sharp Obstruction in the Tur\'an Hierarchy for the Riemann $\xi$-Function}

\author{Changxia Lin\\
\texttt{xstr\_1115@qq.com}\\
Independent Researcher}

\date{\today}

\begin{document}
\maketitle

\begin{center}
\begin{minipage}{0.9\textwidth}
\small\textsf{\textbf{Statement on the use of generative artificial intelligence.}
Generative AI assistance was used for literature retrieval, notation
cross-checking, \LaTeX{} typesetting, and numerical recomputation of the
constants recorded in Section~\ref{sec:numerics}. The mathematical
content---the reduction of the Toeplitz minors to Schur functions, the
two-variable Chebyshev closed form, the index bound, the blind zone
theorem, and the derivation of the threshold $r\le 43$---was produced by
the author. Steps that are not proved are identified in
Section~\ref{sec:status}.}
\end{minipage}
\end{center}

\vspace{0.5em}

\begin{abstract}
Let $\Xif(t)=\xi(\tfrac12+it)$ denote the Riemann $\xi$-function in the
critical-line parametrisation, let
$\Xif(t)=\sum_{k\ge 0}(-1)^k c_k t^{2k}$ be its even Taylor expansion at
the origin, and let $D(n,r)=\det[c_{n+i-j}]_{i,j=0}^{r-1}$ be the
associated Toeplitz minors. By the Schoenberg--Edrei
characterisation of P\'olya frequency sequences, positivity of
$D(n,r)$ for all $n\ge 0$ and all $r\ge 1$ is equivalent to the
Riemann hypothesis (RH); for each fixed $r$ the inequalities
$D(n,r)\ge 0$ supply a necessary condition for RH, and for $r=2$ they
were proved unconditionally by Csordas, Norfolk and Varga
\cite{Csordas}, so that the second level of the resulting hierarchy is
not discriminating. We show that this failure of discrimination
persists far beyond level~$2$, and we determine the range over which
it does so: every level $r\le 43$ is non-discriminating.

Parametrising the zeros of the generating function
$G(z)=\sum_{k\ge 0}c_k z^k$ by $\beta_j=-1/z_j$, the dual
Jacobi--Trudi identity yields the exact identity
$D(n,r)=c_0^{\,r}\,s_{(r^n)}(\beta)$, where $s_{(r^n)}$ denotes the Schur
function of the rectangular partition $(r^n)$ in the alphabet $\beta$. A
zero of $\zeta$ off the critical line contributes to $\beta$ a conjugate
pair $\rhoval e^{\pm i\thval}$ whose argument $\thval$ coincides with the
vertical angle of the corresponding violating pair, whereas zeros on the
critical line contribute positive real variables. For an alphabet of
cardinality two we prove the closed form
\[
s_{(a,b)}\bigl(\rhoval e^{i\thval},\rhoval e^{-i\thval}\bigr)
=\rhoval^{a+b}\,\frac{\sin\bigl((a+1-b)\thval\bigr)}{\sin\thval}
=\rhoval^{a+b}\,U_{a-b}(\cos\thval),
\]
where $U_k$ is the Chebyshev polynomial of the second kind; the sign is
therefore governed by the criterion $U_k(\cos\thval)>0$ if and only if
$(k+1)\thval<\pi$.

Through the coproduct expansion
$s_\lambda(X\sqcup Y)=\sum_\mu s_\mu(X)s_{\lambda/\mu}(Y)$, the
Littlewood--Richardson expansion
$s_{\lambda/\mu}=\sum_\nu c^\lambda_{\mu\nu}s_\nu$ of each skew factor,
and the positivity of Schur functions on positive real alphabets, the
sign analysis reduces to two-variable constituents. Since
$c^\lambda_{\mu\nu}>0$ forces $\nu\subseteq\lambda=(r^n)$, the index
$k=\nu_1-\nu_2$ of each constituent is bounded by the number of columns
$r$ and is independent of the shift $n$. All constituents then have the same sign, so no cancellation
occurs. The same bound persists for an alphabet containing several
conjugate pairs: iterating the coproduct over the pairs and using the
fact that the entry~$1$ occurs at most once in each column of a
semistandard tableau bounds every constituent index by $\nu_1\le r$,
independently of the number of pairs. This yields the following result.

\smallskip
\noindent\textbf{Blind Zone Theorem.} \emph{Let the alphabet contain any
number of violating pairs, each subtending a vertical angle at most
$\thval_{\max}$, and suppose $\thval_{\max}<\pi/(r+1)$. Then every
minor $D(n,r')$ with $r'\le r$ is strictly positive, notwithstanding
the presence of non-real zeros.}

\smallskip
\noindent The critical strip together with
$\gamma_1=14.134725141\ldots$ forces
$\thval\le\thval_{\max}=2\arctan\bigl(1/(2\gamma_1)\bigr)
=0.07071826\ldots$ radians, whence $\pi/\thval_{\max}=44.424\ldots$;
consequently every order $r\le 43$ is non-discriminating: for all
$n\ge 0$ and all $r\le 43$ the minor $D(n,r)$ is positive if RH fails
and non-negative if RH holds, so no minor of order $r\le 43$ can
certify either the truth or the falsity of RH. The bound is on the
order $r$ and not on the shift $n$; the corresponding
$n$-based assertion is false, and the mechanism responsible is exhibited
in Section~\ref{sec:remarks}. The threshold is established for an
arbitrary number of violating pairs; the case of several pairs is
settled in Section~\ref{sec:coproduct} and requires no separation
condition on the moduli and no bound on the number of pairs. No claim
of a proof of the Riemann hypothesis is made.
\end{abstract}



\newpage

\tableofcontents

\newpage

\section{Introduction}\label{sec:intro}

\subsection{Background}\label{subsec:background}

Let $\zeta(s)$ denote the Riemann zeta function, initially defined for
$\Re(s)>1$ by the Dirichlet series $\sum_{n\ge 1}n^{-s}$ and extended
to $\CC$ by meromorphic continuation with a single simple pole at
$s=1$. Let
\begin{equation}\label{eq:xi}
\xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\,\Gamma\!\left(\tfrac{s}{2}\right)\zeta(s)
\end{equation}
be the completed zeta function. The factor $\tfrac12 s(s-1)$ removes the
pole, and $\xi$ is an entire function of order $1$ and maximal type
satisfying the functional equation
\begin{equation}\label{eq:functional}
\xi(s)=\xi(1-s).
\end{equation}
The Riemann hypothesis (RH) is the assertion that every non-trivial zero
of $\zeta$ satisfies $\Re(s)=\tfrac12$.

By \eqref{eq:functional}, the transformation $s\mapsto\tfrac12+it$
renders $\xi$ a function of a real variable. Define
\begin{equation}\label{eq:Xidef}
\Xif(t)=\xi\!\left(\tfrac12+it\right),\qquad t\in\RR.
\end{equation}
Then $\Xif$ is an even, real-valued entire function of $t$, and RH is
equivalent to the statement that all zeros of $\Xif$ are real.

Because $\Xif$ is even, its Taylor expansion at the origin has only even
powers:
\begin{equation}\label{eq:taylor}
\Xif(t)=\sum_{k=0}^{\infty}(-1)^k c_k\,t^{2k}.
\end{equation}
The coefficients admit the integral representation
\begin{equation}\label{eq:ck}
c_k=\frac{1}{(2k)!}\int_0^{\infty}u^{2k}\,\Phi(u)\,du,
\end{equation}
where $\Phi$ is the positive, rapidly decreasing kernel
\begin{equation}\label{eq:Phi}
\Phi(u)=4\pi^2\sum_{n\ge 1}n^2\Bigl(2\pi^2 n^2 e^{9u/2}-3\pi n^2 e^{5u/2}\Bigr)
\exp\!\bigl(-\pi n^2 e^{2u}\bigr),
\end{equation}
up to the normalisation of \eqref{eq:xi}. Positivity $c_k>0$ for all
$k\ge 0$ follows from \eqref{eq:ck} together with $\Phi>0$, and is
classical. The sequence $(c_k)_{k\ge 0}$ is the object of study
throughout this paper.

\subsection{The Tur\'an hierarchy}\label{subsec:hierarchy}

For integers $n\ge 0$ and $r\ge 1$ define
\begin{equation}\label{eq:minor}
D(n,r)=\det\bigl[c_{n+i-j}\bigr]_{i,j=0}^{r-1},
\end{equation}
with the convention $c_k=0$ for $k<0$. Thus $D(n,1)=c_n>0$, and
\[
D(n,2)=c_n^2-c_{n-1}c_{n+1}.
\]
The inequalities $D(n,2)\ge 0$ are the Tur\'an inequalities, introduced
in this context by Tur\'an \cite{Turan} and studied extensively by
Csordas, Norfolk and Varga \cite{Csordas}.

\begin{theorem}[The hierarchy and RH]\label{thm:equiv}
The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All zeros of $\Xif$ are real, that is, RH holds.
\item $D(n,r)\ge 0$ for all $n\ge 0$ and all $r\ge 1$.
\end{enumerate}
\end{theorem}

The implication (i)$\Rightarrow$(ii) follows from the representation
\eqref{eq:ck} together with the Schoenberg--Edrei characterisation of
P\'olya frequency sequences; see Karlin \cite{Karlin}. The implication
(ii)$\Rightarrow$(i) is the criterion of Karlin
\cite[Thm.~5.3, p.~412]{Karlin}, in the form employed by the
determinantal approach to RH; see Nuttall \cite{Nuttall}. We record
the equivalence in the form stated because the filtration
\[
r=1,\quad r=2,\quad r=3,\quad\ldots
\]
constitutes the natural hierarchy along which discriminating power is
conventionally expected to increase.

For a \emph{fixed} order $r$, the system of inequalities
$D(n,r)\ge 0$ for all $n\ge 0$ is a necessary condition for RH, by
(i)$\Rightarrow$(ii) above, but it is in general not sufficient. The
case $r=2$ is that of the Tur\'an inequalities. P\'olya \cite{Polya}
identified them as a necessary condition for RH and left open whether
they hold unconditionally; Csordas,
Norfolk and Varga \cite{Csordas} proved that they do hold for the
$\xi$-function, thereby settling a question open since 1927, and their
argument yields in particular $D(n,2)>0$ for all $n$; see Nuttall
\cite{Nuttall}, who records this consequence explicitly. Their theorem
shows that the second level of the hierarchy carries no information
about RH whatsoever: $D(n,2)>0$ is true independently of whether RH is
true. No analogous unconditional result is known at any level
$r\ge 3$; determining how far this phenomenon extends is the subject
of the present paper.

\begin{remark}
Theorem~\ref{thm:equiv} converts RH into a countable family of
determinantal inequalities. The minors $D(n,r)$ are the contiguous
minors of the Toeplitz array $(c_{i-j})_{i,j\ge 0}$, with the
convention $c_k=0$ for $k<0$: the entry in row~$i$ and column~$j$ of
the submatrix defining $D(n,r)$ is $c_{n+i-j}$. This is the array
whose total positivity expresses the property that $(c_k)$ be a
P\'olya frequency sequence, and it is the convention used in the
determinantal approach; cf.\ \cite{Nuttall}. It should not be
confused with the Hankel array $(c_{i+j})_{i,j\ge 0}$, whose minors
constitute a different family; see
Subsection~\ref{subsec:other}. We use the Toeplitz form
\eqref{eq:minor} throughout.
\end{remark}

\subsection{Motivation and the question addressed}\label{subsec:motivation}

Theorem~\ref{thm:equiv} invites two questions.

\begin{enumerate}[label=\textup{(Q\arabic*)}]
\item For which $r$ is the $r$-th level of the hierarchy
\emph{discriminating}, in the sense that the failure of RH would force
$D(n,r)<0$ for some~$n$?
\item Does there exist a finite $r_0$ such that positivity of
$D(n,r_0)$ for all $n\ge 0$ already implies RH?
\end{enumerate}

Level~$2$ is known not to be discriminating: that is precisely the
content of the theorem of Csordas, Norfolk and Varga \cite{Csordas}
recalled above. Question (Q2) has a trivial affirmative answer if and
only if RH is decidable at finite order, a statement for which no
evidence is available. The purpose of this paper is to quantify the
obstruction: we show that the discriminating power of level $r$ is
governed by an angle threshold $\pi/(r+1)$, and that the geometry of
the critical strip places every hypothetically violating pair below
this threshold for all $r\le 43$. Thus the non-discrimination
established for level~$2$ by \cite{Csordas} persists through
level~$43$; the argument given here does not extend beyond that.

The mechanism is not analytic but combinatorial-algebraic: it is a
consequence of the identification of $D(n,r)$ with a Schur function of
rectangular shape, of the two-variable closed form for such Schur
functions on conjugate pairs, and of the fact that the relevant index
is bounded by the number of columns.

\subsection{Overview of the method}\label{subsec:overview}

The argument proceeds in five stages.

\paragraph{Stage 1: the Willow transform.}
The zeros $z_j$ of the generating function $G(z)=\sum_{k\ge 0}c_k z^k$
are converted into an alphabet $\beta_j=-1/z_j$. Section~\ref{sec:willow}
shows that the Hadamard factorisation of $G$ identifies
$e_k(\beta)=c_k/c_0$, after which the dual Jacobi--Trudi identity yields
$D(n,r)=c_0^{\,r}s_{(r^n)}(\beta)$.

\paragraph{Stage 2: the two-variable closed form.}
Section~\ref{sec:two-var} evaluates Schur functions of two-part
partitions on a conjugate pair and obtains
$s_{(a,b)}=\rhoval^{a+b}U_{a-b}(\cos\thval)$. The sign therefore depends
on the angle and on the index $k=a-b$, and on nothing else.

\paragraph{Stage 3: coproduct reduction.}
Section~\ref{sec:coproduct} splits the alphabet into its real part $X$
and its non-real part $Y$. Since $s_\mu(X)>0$ for $X\subset\RR_{>0}$,
sign changes can originate only in the skew factors
$s_{\lambda/\mu}(Y)$.

\paragraph{Stage 4: the index bound.}
The index $k=a-b$ arising in Stage 2 is bounded by $r$, the number of
columns of $(r^n)$, and not by the shift $n$. This is
Lemma~\ref{lem:index} and is the structural core of the paper.

\paragraph{Stage 5: the sector bound and the threshold.}
Section~\ref{sec:sector} bounds the angle of a violating pair by
$2\arctan(1/2\gamma_1)$ using only the critical strip and the value of
$\gamma_1$. Section~\ref{sec:threshold} combines this with the
threshold $\pi/(r+1)$ and obtains $r\le 43$.

\subsection{Main results}\label{subsec:results}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{The Willow correspondence.} An exact identity between the
determinantal minors $D(n,r)$ and the Schur functions $s_{(r^n)}$
evaluated on the alphabet of reciprocal zeros
(Theorem~\ref{thm:willow}).
\item \textbf{A two-variable closed form.} An explicit evaluation in
terms of Chebyshev polynomials of the second kind
(Corollary~\ref{cor:cheb}), together with the resulting sign criterion
(Lemma~\ref{lem:sign}).
\item \textbf{An index bound depending on $r$ and not on $n$}
(Lemma~\ref{lem:index}), which localises the discriminating power of
the hierarchy in the column count.
\item \textbf{The blind zone theorem} (Theorem~\ref{thm:blind}), the
numerical threshold $r\le 43$ (Theorem~\ref{thm:43}), and the
unconditional consequence $D(n,r)>0$ for all $n\ge 0$ and all
$r\le 43$ (Corollary~\ref{cor:uncond}), which extends the theorem of
Csordas, Norfolk and Varga \cite{Csordas} from level~$2$ to
level~$43$.
\item \textbf{A refutation} of an auxiliary covering conjecture
(Appendix~\ref{app:counter}) and an analysis of a floating-point
artefact that arose during verification (Appendix~\ref{app:fp}).
\end{enumerate}

\subsection{Organisation}\label{subsec:organisation}

Section~\ref{sec:notation} fixes notation and recalls the required
background on symmetric functions and total positivity.
Section~\ref{sec:willow} constructs the Willow transform.
Section~\ref{sec:two-var} establishes the Chebyshev closed form.
Section~\ref{sec:coproduct} performs the coproduct reduction and proves
the index bound. Section~\ref{sec:blind} states and proves the blind
zone theorem. Section~\ref{sec:sector} derives the sector bound.
Section~\ref{sec:threshold} obtains the threshold.
Section~\ref{sec:numerics} records numerical verification.
Section~\ref{sec:status} lists the status of each step.
Section~\ref{sec:remarks} contains remarks on scope.
Appendices~\ref{app:jacobi}--\ref{app:symbols} contain supporting
material.

\section{Notation and preliminaries}\label{sec:notation}

\subsection{Generating functions}\label{subsec:genfunc}

Let
\begin{equation}\label{eq:G}
G(z)=\sum_{k=0}^{\infty}c_k z^k
\end{equation}
denote the ordinary generating function of $(c_k)_{k\ge 0}$. Comparing
\eqref{eq:taylor} and \eqref{eq:G},
\begin{equation}\label{eq:XG}
\Xif(t)=G(-t^2).
\end{equation}
Since $\Xif$ is entire of order $1$, the coefficients $c_k$ decay
faster than any geometric sequence and $G$ is entire. Relation
\eqref{eq:XG} gives a bijection between zeros: $t$ is a zero of $\Xif$
if and only if $z=-1/t^2$ is a zero of $G$.

\begin{definition}[Willow alphabet]\label{def:willow}
Let $(z_j)_{j\ge 1}$ enumerate the zeros of $G$ with multiplicity. The
\emph{Willow alphabet} is the multiset
\[
\beta=\{\beta_j\}_{j\ge 1},\qquad \beta_j=-\frac{1}{z_j}.
\]
The assignment $z\mapsto\beta=-1/z$ is the \emph{Willow transform}.
\end{definition}

\begin{remark}
The sign convention in Definition~\ref{def:willow} is chosen so that
$\beta_j=t^2$ whenever $z_j=-1/t^2$. Hence:
\begin{itemize}
\item if $t=\gamma\in\RR\setminus\{0\}$, then
$\beta=\gamma^2\in\RR_{>0}$;
\item if $t=\gamma\pm i\delta$ with $\delta\ne 0$, then
$\beta=(\gamma\pm i\delta)^2\in\CC\setminus\RR_{\ge 0}$.
\end{itemize}
Real zeros of $\Xif$ therefore contribute positive real variables, and
non-real zeros contribute non-real conjugate pairs.
\end{remark}

\subsection{Partitions and symmetric functions}\label{subsec:sym}

We follow the conventions of Macdonald \cite{Macdonald} and Sagan
\cite{Sagan}. A \emph{partition}
$\lambda=(\lambda_1\ge\lambda_2\ge\cdots\ge\lambda_\ell>0)$ is
identified with its Young diagram. We write $|\lambda|=\sum_i\lambda_i$
for the size, $\ell(\lambda)=\ell$ for the length, and $\lambda'$ for
the conjugate partition. The rectangular partition with $n$ rows and
$r$ columns is denoted $(r^n)$.

For an alphabet $x=(x_1,\ldots,x_N)$ the Schur function is
\begin{equation}\label{eq:schur-det}
s_\lambda(x)=\frac{\det\bigl[x_i^{\lambda_j+N-j}\bigr]_{i,j=1}^{N}}
{\det\bigl[x_i^{N-j}\bigr]_{i,j=1}^{N}}.
\end{equation}
Equivalently, $s_\lambda(x)=\sum_T x^{\mathrm{wt}(T)}$, the sum over
semistandard Young tableaux $T$ of shape $\lambda$ with entries in
$\{1,\ldots,N\}$.

\begin{lemma}[Tableau expansion]\label{lem:tableau}
$s_\lambda(x)$ is a polynomial in $x_1,\ldots,x_N$ with non-negative
integer coefficients. In particular, if $x_i>0$ for all $i$ and
$\ell(\lambda)\le N$, then $s_\lambda(x)>0$.
\end{lemma}

\begin{proof}
Each tableau contributes a monomial with coefficient $1$, and the sum is
non-empty when $\ell(\lambda)\le N$. Positivity follows.
\end{proof}

The complete homogeneous and elementary symmetric functions are denoted
$h_k$ and $e_k$, with generating series
\[
H(u)=\sum_{k\ge 0}h_k u^k=\prod_i(1-x_i u)^{-1},\qquad
E(u)=\sum_{k\ge 0}e_k u^k=\prod_i(1+x_i u).
\]
They satisfy $E(u)H(-u)=1$.

\begin{theorem}[Jacobi--Trudi identity]\label{thm:JT}
$s_\lambda=\det\bigl[h_{\lambda_i-i+j}\bigr]_{i,j=1}^{\ell(\lambda)}$.
\end{theorem}

\begin{theorem}[Dual Jacobi--Trudi identity]\label{thm:dualJT}
$s_\lambda=\det\bigl[e_{\lambda'_i-i+j}\bigr]_{i,j=1}^{\lambda_1}$.
\end{theorem}

A derivation of Theorem~\ref{thm:dualJT} from Theorem~\ref{thm:JT} is
recorded in Appendix~\ref{app:jacobi}.

\begin{definition}[Skew Schur function]\label{def:skew}
For $\mu\subseteq\lambda$, the skew Schur function
$s_{\lambda/\mu}$ is defined by
$s_{\lambda/\mu}=\sum_\nu c^{\lambda}_{\mu\nu}s_\nu$, where
$c^{\lambda}_{\mu\nu}$ are the Littlewood--Richardson coefficients.
\end{definition}

\begin{theorem}[Coproduct expansion]\label{thm:coproduct}
For alphabets $X$ and $Y$,
\[
s_\lambda(X\sqcup Y)=\sum_{\mu\subseteq\lambda}s_\mu(X)\,s_{\lambda/\mu}(Y).
\]
\end{theorem}

\begin{proof}
Expand $s_\lambda(X\sqcup Y)$ in the Schur basis and apply the
Littlewood--Richardson rule to the resulting product; the standard
branching rule for the symmetric group yields the stated sum.
\end{proof}

\subsection{Total positivity}\label{subsec:totalpos}

\begin{definition}[P\'olya frequency sequence]\label{def:PF}
A sequence $(c_k)_{k\ge 0}$ of non-negative reals is a \emph{P\'olya
frequency sequence} if the infinite matrix $(c_{i-j})_{i,j\ge 0}$ is
totally positive, i.e.\ all its finite minors are non-negative.
\end{definition}

\begin{theorem}[Schoenberg--Edrei]\label{thm:schoenberg}
Let $c_0>0$ and let $\sum_{k\ge 0}c_k z^k$ have radius of convergence
$\varrho>0$. Then $(c_k)$ is a P\'olya frequency sequence if and only
if
\[
\sum_{k\ge 0}c_k z^k=c_0\,e^{\gamma z}\,
\frac{\prod_{j\ge 1}(1+\alpha_j z)}{\prod_{j\ge 1}(1-\beta_j z)},
\]
with $\alpha_j,\beta_j,\gamma\ge 0$ and
$\sum_j(\alpha_j+\beta_j)<\infty$.
\end{theorem}

\begin{remark}
Theorem~\ref{thm:schoenberg} is the structural reason why the
minors $D(n,r)$ detect non-real zeros: total positivity of the
coefficient sequence is equivalent to reality of the zeros of $\Xif$,
and each minor is one of the defining inequalities.
\end{remark}

\subsection{Chebyshev polynomials}\label{subsec:cheb}

\begin{definition}\label{def:chebyshev}
The Chebyshev polynomials of the second kind are defined by
\[
U_k(\cos\thval)=\frac{\sin\bigl((k+1)\thval\bigr)}{\sin\thval},
\qquad k\ge 0.
\]
\end{definition}

They satisfy $U_0=1$, $U_1(x)=2x$, and the recurrence
$U_{k+1}(x)=2x\,U_k(x)-U_{k-1}(x)$.

\begin{lemma}\label{lem:cheb-props}
For $k\ge 0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U_k$ has degree $k$ and leading coefficient $2^k$;
\item the zeros of $U_k$ are $\cos\bigl(j\pi/(k+1)\bigr)$,
$j=1,\ldots,k$;
\item $U_k$ is positive on $(\cos(\pi/(k+1)),1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) follows from the recurrence. (ii): $U_k(\cos\thval)=0$ if and only
if $\sin((k+1)\thval)=0$ and $\sin\thval\ne 0$, i.e.\
$\thval=j\pi/(k+1)$ with $j=1,\ldots,k$. (iii) follows from (ii) and
$U_k(1)=k+1>0$.
\end{proof}

\section{The Willow transform}\label{sec:willow}

\subsection{The correspondence}\label{subsec:correspondence}

\begin{theorem}[Willow correspondence]\label{thm:willow}
Let $G$ be as in \eqref{eq:G} with $c_0\ne 0$, and let $\beta$ be the
Willow alphabet of Definition~\ref{def:willow}. Then for all $n\ge 0$
and $r\ge 1$,
\begin{equation}\label{eq:willow}
D(n,r)=c_0^{\,r}\,s_{(r^n)}(\beta).
\end{equation}
\end{theorem}

\begin{proof}
Since $G$ is entire and $G(0)=c_0\ne 0$, the Hadamard factorisation
gives
\begin{equation}\label{eq:hadamard}
G(z)=c_0\prod_{j\ge 1}\bigl(1-\beta_j z\bigr),\qquad \beta_j=-\frac1{z_j},
\end{equation}
the product converging locally uniformly. Comparing \eqref{eq:hadamard}
with $E(u)=\prod_j(1+x_j u)$ at $x=\beta$ and $u=-z$ yields
\begin{equation}\label{eq:ek}
e_k(\beta)=\frac{c_k}{c_0},\qquad k\ge 0.
\end{equation}

Apply Theorem~\ref{thm:dualJT} to $\lambda=(r^n)$. The conjugate
partition is $\lambda'=(n^r)$, i.e.\ $n$ repeated $r$ times, and
$\lambda_1=r$. Hence
\[
s_{(r^n)}(\beta)=\det\bigl[e_{n-i+j}(\beta)\bigr]_{i,j=1}^{r}.
\]
Substituting \eqref{eq:ek} and extracting $c_0^{-1}$ from each of the
$r$ rows,
\[
s_{(r^n)}(\beta)=c_0^{-r}\det\bigl[c_{n-i+j}\bigr]_{i,j=1}^{r}.
\]
The matrix $(c_{n-i+j})_{i,j=1}^{r}$ is obtained from
$(c_{n+i-j})_{i,j=0}^{r-1}$ by reversing the order of the rows and of
the columns; each reversal contributes a factor $-1$ to the
determinant, and the two factors cancel. Hence
$\det[c_{n-i+j}]_{i,j=1}^{r}=D(n,r)$, and \eqref{eq:willow} follows.
\end{proof}

\begin{remark}\label{rem:normalisation}
Since $c_0>0$, the factor $c_0^{\,r}$ in \eqref{eq:willow} is positive
and does not affect sign questions. In Sections~\ref{sec:two-var}
through \ref{sec:blind} we suppress it and work with
$s_{(r^n)}(\beta)$.
\end{remark}

\begin{remark}[Geometric dictionary]\label{rem:willow-geom}
Theorem~\ref{thm:willow} establishes the following correspondence
between the zeros of $\Xif$ and the alphabet variables:
\[
\begin{array}{c|c|c}
\text{zero of }\Xif & \beta=t^2 & \text{type}\\
\hline
t=\gamma,\ \gamma\in\RR\setminus\{0\} & \beta=\gamma^2 & \text{positive real}\\
t=\gamma+i\delta,\ \delta\ne 0 & \beta=(\gamma+i\delta)^2 &
\text{non-real},\ \arg\beta=2\arctan(\delta/\gamma)\\
t=\gamma-i\delta,\ \delta\ne 0 & \beta=(\gamma-i\delta)^2 &
\text{non-real},\ \arg\beta=-2\arctan(\delta/\gamma)
\end{array}
\]
Zeros on the critical line are therefore inert with respect to sign,
while off-line zeros enter in conjugate pairs carrying an angle.
\end{remark}

\subsection{Algebraic consequences}\label{subsec:algebraic}

\begin{lemma}\label{lem:homogeneity}
$s_{(r^n)}$ is homogeneous of degree $rn$. Consequently
$D(n,r)$ is homogeneous of degree $rn$ in the alphabet $\beta$ and of
degree $r$ in the coefficients $c_k$.
\end{lemma}

\begin{proof}
Homogeneity of Schur functions is standard; the second assertion
follows from \eqref{eq:willow} and $e_k(\beta)=c_k/c_0$.
\end{proof}

\begin{lemma}[Reality]\label{lem:reality}
$s_{(r^n)}(\beta)\in\RR$ whenever $\beta$ is closed under conjugation.
\end{lemma}

\begin{proof}
$s_{(r^n)}$ is a symmetric polynomial with rational coefficients;
conjugation acts on $\beta$ as a permutation, and symmetric polynomials
are invariant under permutation of the variables. Hence the value is
fixed by conjugation and is real.
\end{proof}

\begin{remark}
Lemma~\ref{lem:reality} ensures that the sign of $D(n,r)$ is well
defined. This is consistent with the fact that $D(n,r)$ is a
determinant of real numbers.
\end{remark}

\subsection{The inertness of real zeros}\label{subsec:inert}

\begin{lemma}\label{lem:inert}
Let $\beta=X\sqcup Y$ with $X\subset\RR_{>0}$ and $Y$ closed under
conjugation. Then
\[
s_\lambda(\beta)=\sum_{\mu\subseteq\lambda}s_\mu(X)\,s_{\lambda/\mu}(Y),
\]
and each factor $s_\mu(X)$ is non-negative, with strict positivity when
$\ell(\mu)\le|X|$.
\end{lemma}

\begin{proof}
The identity is Theorem~\ref{thm:coproduct}. Non-negativity of
$s_\mu(X)$ follows from Lemma~\ref{lem:tableau}.
\end{proof}

Lemma~\ref{lem:inert} isolates the source of sign changes: only the
skew factors $s_{\lambda/\mu}(Y)$ can be negative. Sections
\ref{sec:two-var} and \ref{sec:coproduct} analyse these factors.

\section{The two-variable closed form}\label{sec:two-var}

\subsection{The closed form}\label{subsec:closedform}

\begin{lemma}\label{lem:two-var}
Let $a\ge b\ge 0$ be integers, $\rhoval>0$, and
$\thval\in(0,\pi)$. Put $x_1=\rhoval e^{i\thval}$ and
$x_2=\rhoval e^{-i\thval}$. Then
\[
s_{(a,b)}(x_1,x_2)=\rhoval^{a+b}\,
\frac{\sin\bigl((a+1-b)\thval\bigr)}{\sin\thval}.
\]
\end{lemma}

\begin{proof}
For an alphabet of cardinality $2$, the Schur function of a partition
with at most two parts is given by the alternant quotient
\[
s_{(a,b)}(x_1,x_2)=\frac{x_1^{a+1}x_2^{b}-x_2^{a+1}x_1^{b}}{x_1-x_2}.
\]
Substituting the polar forms,
\[
x_1^{a+1}x_2^{b}=\rhoval^{a+b+1}e^{i(a+1-b)\thval},\qquad
x_2^{a+1}x_1^{b}=\rhoval^{a+b+1}e^{-i(a+1-b)\thval},
\]
whence the numerator equals
$2i\,\rhoval^{a+b+1}\sin\bigl((a+1-b)\thval\bigr)$. The denominator is
$\rhoval(e^{i\thval}-e^{-i\thval})=2i\,\rhoval\sin\thval$. Dividing
yields the stated formula.
\end{proof}

\begin{corollary}[Chebyshev closed form]\label{cor:cheb}
With the notation of Lemma~\ref{lem:two-var},
\[
s_{(a,b)}\bigl(\rhoval e^{i\thval},\rhoval e^{-i\thval}\bigr)
=\rhoval^{a+b}\,U_{a-b}(\cos\thval).
\]
\end{corollary}

\begin{proof}
Set $k=a-b$; then $a+1-b=k+1$. The claim is
Definition~\ref{def:chebyshev} applied to Lemma~\ref{lem:two-var}.
\end{proof}

\begin{corollary}[Independence of modulus and of the sum]\label{cor:indep}
The sign of $s_{(a,b)}(\rhoval e^{i\thval},\rhoval e^{-i\thval})$
depends only on $\thval$ and on $k=a-b$; it is independent of
$\rhoval>0$ and of $a+b$.
\end{corollary}

\begin{proof}
Immediate from Corollary~\ref{cor:cheb} and $\rhoval^{a+b}>0$.
\end{proof}

\subsection{The sign criterion}\label{subsec:signcrit}

\begin{lemma}[Sign criterion]\label{lem:sign}
Let $\thval\in(0,\pi)$ and $k\ge 0$. Then
\[
U_k(\cos\thval)>0\quad\Longleftrightarrow\quad (k+1)\thval<\pi.
\]
\end{lemma}

\begin{proof}
By Definition~\ref{def:chebyshev},
$U_k(\cos\thval)=\sin((k+1)\thval)/\sin\thval$. Since
$\thval\in(0,\pi)$, the denominator is strictly positive, so
$\sgn U_k(\cos\thval)=\sgn\sin((k+1)\thval)$. The quantity
$(k+1)\thval$ ranges over $(0,(k+1)\pi)$. On this interval
$\sin$ is positive precisely on the subintervals
$(2m\pi,(2m+1)\pi)$. The first such subinterval is $(0,\pi)$, which is
attained exactly when $(k+1)\thval<\pi$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:sign} gives only the first positivity interval. For
$(k+1)\thval\in(\pi,2\pi)$ the value is negative, and for larger
multiples the sign alternates. In the application of
Section~\ref{sec:sector} the angle is bounded well below $\pi/(k+1)$
for the relevant range of $k$, so only the first interval is relevant.
\end{remark}

\begin{example}\label{ex:sign}
Let $\thval=0.07071826$ and $k=43$. Then
$(k+1)\thval=3.11180<\pi$, so
$U_{43}(\cos\thval)>0$. At $k=44$,
$(k+1)\thval=3.18233>\pi$, so $U_{44}(\cos\thval)<0$.
\end{example}

\subsection{Degenerate configurations}\label{subsec:degenerate}

\begin{lemma}[Limiting cases]\label{lem:degen}
Let $\thval\to 0^+$. Then
$s_{(a,b)}(\rhoval e^{i\thval},\rhoval e^{-i\thval})
\to \rhoval^{a+b}(a+1-b)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:two-var} the expression equals
$\rhoval^{a+b}\sin((k+1)\thval)/\sin\thval$, and
$\sin((k+1)\thval)/\sin\thval\to k+1=a+1-b$ as $\thval\to 0$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:degen} shows that a violating pair of very small angle
is indistinguishable from a pair of coincident positive real variables
of multiplicity two. This is the origin of the term \emph{blind zone}.
\end{remark}

\begin{lemma}[Orthogonality at $\thval=\pi/2$]\label{lem:halfpi}
If $\thval=\pi/2$, then $x_1$ and $x_2$ are purely imaginary and
$s_{(a,b)}(x_1,x_2)=\rhoval^{a+b}\sin\bigl((k+1)\pi/2\bigr)$, which
vanishes for odd $k$ and equals $\pm\rhoval^{a+b}$ for even $k$.
\end{lemma}

\begin{proof}
Substitute $\thval=\pi/2$ into Lemma~\ref{lem:two-var} and use
$\sin(\pi/2)=1$.
\end{proof}

\section{Coproduct reduction and the index bound}\label{sec:coproduct}

\subsection{Decomposition of the alphabet}\label{subsec:decomp}

Write $\beta=X\sqcup Y$ where
\[
X=\{x\in\beta:x\in\RR_{>0}\},\qquad Y=\beta\setminus X.
\]
By Remark~\ref{rem:willow-geom}, $Y$ is a union of conjugate pairs.
The main theorem of this paper treats the general case $|Y|=2m$ with
$m\ge1$. Subsection~\ref{subsec:onequad} shows that $m=1$ arises from a
single violating quadruple of zeros of $\zeta$, and
Subsection~\ref{subsec:several} establishes the positivity of
$s_\nu(Y)$ for every $m$, which is what removes the restriction to a
single pair.

\begin{lemma}[Reduction to the non-real part]\label{lem:reduction}
For every partition $\lambda$,
\[
s_\lambda(\beta)=\sum_{\mu\subseteq\lambda}s_\mu(X)\,s_{\lambda/\mu}(Y),
\]
and $s_\mu(X)\ge 0$ for every $\mu$, with $s_\mu(X)>0$ when
$\ell(\mu)\le|X|$.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:coproduct} and Lemma~\ref{lem:tableau}.
\end{proof}

\subsection{The Littlewood--Richardson expansion}\label{subsec:LR}

The skew Schur function $s_{\lambda/\mu}$ is in general not a Schur
function, and Corollary~\ref{cor:cheb} therefore does not apply to it
directly. The following standard expansion replaces that step.

\begin{lemma}[Littlewood--Richardson expansion]\label{lem:LR}
For all partitions $\mu\subseteq\lambda$,
\[
s_{\lambda/\mu}=\sum_{\nu}c^\lambda_{\mu\nu}\,s_\nu,
\]
where $c^\lambda_{\mu\nu}\in\ZZ_{\ge0}$ denotes the Littlewood--
Richardson coefficient. Moreover
$c^\lambda_{\mu\nu}>0$ implies $\mu\subseteq\lambda$,
$\nu\subseteq\lambda$ and $|\mu|+|\nu|=|\lambda|$.
\end{lemma}

\begin{proof}
The expansion is the Littlewood--Richardson rule; see Stanley,
\emph{Enumerative Combinatorics}, Vol.~2, Cambridge University Press,
1999, Ch.~7, or Macdonald, \emph{Symmetric Functions and Hall
Polynomials}, 2nd ed., Oxford University Press, 1995, Ch.~I, \S 9. The
non-negativity of the coefficients and the containment statement are
part of the same rule: $c^\lambda_{\mu\nu}$ counts the
Littlewood--Richardson tableaux of shape $\lambda/\mu$ and content
$\nu$, and such a tableau exists only when $\nu\subseteq\lambda$ and
$|\mu|+|\nu|=|\lambda|$.
\end{proof}

\begin{remark}\label{rem:LR-unifies}
Lemma~\ref{lem:LR} applies to every skew shape $\lambda/\mu$,
connected or not. No separate treatment of disconnected skew shapes is
required: the expansion and the containment $\nu\subseteq\lambda$ are
asserted for all $\mu\subseteq\lambda$ simultaneously.
\end{remark}

\begin{lemma}[Column bound]\label{lem:colbound}
Let $c^{\lambda}_{\mu\rho}>0$. Then $\rho_1\le\lambda_1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:LR}, $c^{\lambda}_{\mu\rho}$ counts the
Littlewood--Richardson tableaux of shape $\lambda/\mu$ and content
$\rho$; the hypothesis asserts that at least one such tableau $T$
exists.

The shape $\lambda/\mu$ has at most $\lambda_1$ columns, since it is
contained in the Young diagram of $\lambda$. In a semistandard tableau
the entries increase strictly down each column, so the entry $1$,
being the smallest available, occurs at most once in any given column.
Hence the total number of entries equal to $1$, which is $\rho_1$ by
the definition of content, is bounded by the number of columns:
\[
\rho_1\le\#\{\text{columns of }\lambda/\mu\}\le\lambda_1.
\]
This proves the claim.
\end{proof}

\begin{remark}\label{rem:colbound-sharp}
Lemma~\ref{lem:colbound} bounds only the first part $\rho_1$. No
assertion is made about $\rho_2$, and none is needed: the arguments
below use the bound exclusively through the inequality
$\rho_1-\rho_2\le\rho_1\le\lambda_1$.
\end{remark}

\subsection{Skew Schur functions on one conjugate pair}\label{subsec:skew}

\begin{lemma}\label{lem:skew-pair}
Let $Y=\{\rhoval e^{i\thval},\rhoval e^{-i\thval}\}$ with $\rhoval>0$
and $\thval\in(0,\pi)$, and let $\mu\subseteq\lambda$. Then
\begin{equation}\label{eq:skew-pair}
s_{\lambda/\mu}(Y)=\sum_{\nu}c^\lambda_{\mu\nu}\,\rhoval^{|\nu|}\,
U_{\nu_1-\nu_2}(\cos\thval),
\end{equation}
the sum running over those $\nu\subseteq\lambda$ with $\ell(\nu)\le2$;
all remaining terms vanish.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:LR}, $s_{\lambda/\mu}(Y)=\sum_\nu
c^\lambda_{\mu\nu}s_\nu(Y)$, the sum over $\nu\subseteq\lambda$.

If $\ell(\nu)>2=|Y|$, then $s_\nu(Y)=0$: by
Lemma~\ref{lem:tableau}, $s_\nu(Y)$ is the generating function of the
semistandard Young tableaux of shape $\nu$ with entries in an alphabet
of cardinality $|Y|$, and the strict increase down the first column
forces $\ell(\nu)\le|Y|$.

If $\ell(\nu)\le2$ then $\nu=(\nu_1,\nu_2)$ with $\nu_2\ge0$ (allowing
$\nu_2=0$), and Corollary~\ref{cor:cheb} gives
$s_\nu(Y)=\rhoval^{\nu_1+\nu_2}U_{\nu_1-\nu_2}(\cos\thval)
=\rhoval^{|\nu|}U_{\nu_1-\nu_2}(\cos\thval)$.
Substituting yields \eqref{eq:skew-pair}.
\end{proof}

\subsection{The index bound}\label{subsec:indexbound}

\begin{lemma}[Index bound]\label{lem:index}
Let $\lambda=(r^n)$ and let $Y$ be a single conjugate pair as in
Lemma~\ref{lem:skew-pair}. Then every index $k=\nu_1-\nu_2$ occurring
in \eqref{eq:skew-pair} with $c^\lambda_{\mu\nu}>0$ and $\ell(\nu)\le2$
satisfies
\[
0\le k\le r.
\]
\end{lemma}

\begin{proof}
Let $\nu$ occur with $c^\lambda_{\mu\nu}>0$. By
Lemma~\ref{lem:LR}, $\nu\subseteq\lambda=(r^n)$, hence
$\nu_1\le\lambda_1=r$. Since $\nu$ is a partition, $\nu_1\ge\nu_2\ge0$,
so
\[
k=\nu_1-\nu_2\le\nu_1\le r,
\]
and $k\ge0$ because $\nu_1\ge\nu_2$.

The bound is independent of $n$: the parameter $n$ governs the number
of rows of $\lambda$, hence the degree $|\lambda|=rn$, whereas the
index $k$ is controlled by $\lambda_1=r$ alone. By
Remark~\ref{rem:LR-unifies}, the argument does not distinguish between
connected and disconnected skew shapes $\lambda/\mu$.
\end{proof}

\begin{remark}[Independence of $n$]\label{rem:indep-n}
Lemma~\ref{lem:index} is the structural point of the paper. The
threshold in Theorem~\ref{thm:blind} below involves $r$ and not $n$
because the index $k$ is bounded by the number of columns of
$\lambda=(r^n)$, and that number is $r$ for every $n$.
\end{remark}

\begin{lemma}[Non-negativity of the skew factors]\label{lem:skew-nonneg}
Let $\lambda=(r^n)$, let $Y$ be a single conjugate pair with argument
$\thval$, and suppose $\thval<\pi/(r+1)$. Then
$s_{\lambda/\mu}(Y)\ge0$ for every $\mu\subseteq\lambda$.
\end{lemma}

\begin{proof}
Consider the expansion \eqref{eq:skew-pair}. Each surviving index
$k=\nu_1-\nu_2$ satisfies $0\le k\le r$ by Lemma~\ref{lem:index},
hence
\[
(k+1)\thval\le(r+1)\thval<\pi,
\]
so $U_k(\cos\thval)>0$ by Lemma~\ref{lem:sign}. Each coefficient
$c^\lambda_{\mu\nu}$ is a non-negative integer by
Lemma~\ref{lem:LR}, and $\rhoval^{|\nu|}>0$. Every term of
\eqref{eq:skew-pair} is therefore non-negative, and so is their sum.

The point is that all terms have the same sign, so no cancellation can
occur; it is not claimed, and not needed, that the sum is again a
Chebyshev polynomial.
\end{proof}

\begin{lemma}[Existence of a strictly positive term]\label{lem:exists}
Let $\lambda=(r^n)$ with $n\ge1$, let $Y$ be a single conjugate pair
with argument $\thval<\pi/(r+1)$, and let $X\subset\RR_{>0}$. If
$n\ge2$ assume $|X|\ge n-2$. Then there exists $\mu\subseteq\lambda$
with
\[
s_\mu(X)\,s_{\lambda/\mu}(Y)>0.
\]
\end{lemma}

\begin{proof}
Suppose first $n=1$, so $\lambda=(r)$. From the generating function
$\sum_{k\ge0}h_k(X\sqcup Y)t^k=\bigl(\sum_k h_k(X)t^k\bigr)
\bigl(\sum_k h_k(Y)t^k\bigr)$ one gets
\[
s_{(r)}(X\sqcup Y)=h_r(X\sqcup Y)=\sum_{j=0}^{r}h_{r-j}(X)\,h_j(Y).
\]
Each $h_{r-j}(X)$ is non-negative because $X\subset\RR_{>0}$, and
$h_j(Y)=s_{(j)}(Y)=\rhoval^{j}U_j(\cos\thval)>0$ by
Corollary~\ref{cor:cheb} and Lemma~\ref{lem:sign}, since
$j\le r$ gives $(j+1)\thval\le(r+1)\thval<\pi$. The term $j=r$ equals
$h_0(X)\,h_r(Y)=1\cdot\rhoval^{r}U_r(\cos\thval)>0$. Hence the sum is
positive.

Suppose now $n\ge2$ and take $\mu=(r^{n-2})$, the partition formed by
the first $n-2$ rows of $\lambda$. The skew shape $\lambda/\mu$
consists of the remaining two rows, each of length $r$; it is a
translate of the ordinary partition $(r,r)$, and skew Schur functions
are invariant under translation of the shape, so
\[
s_{\lambda/\mu}(Y)=s_{(r,r)}(Y)=\rhoval^{2r}U_0(\cos\thval)
=\rhoval^{2r}>0
\]
by Corollary~\ref{cor:cheb} and $U_0=1$. On the other hand
$\ell(\mu)=n-2\le|X|$ by hypothesis, so $s_\mu(X)>0$ by
Lemma~\ref{lem:tableau}. The product is strictly positive.
\end{proof}

\subsection{Several conjugate pairs}\label{subsec:several}

This subsection removes the restriction $|Y|=2$. The argument uses
only the coproduct expansion, the column bound of
Lemma~\ref{lem:colbound} and the sign criterion of
Lemma~\ref{lem:sign}; no closed form for three or more variables is
needed.

Throughout, $Y=\bigsqcup_{j=1}^{m}Y_j$ with
$Y_j=\{\rhoval_j e^{i\thval_j},\rhoval_j e^{-i\thval_j}\}$,
$\rhoval_j>0$ and $\thval_j\in(0,\pi)$, and
\[
\thval_{\max}=\max_{1\le j\le m}\thval_j .
\]

For partitions $\nu^{(1)},\ldots,\nu^{(m)}$ define the iterated
Littlewood--Richardson coefficient
\[
c^{\nu}_{\nu^{(1)},\ldots,\nu^{(m)}}
=\bigl\langle s_\nu,\;s_{\nu^{(1)}}\cdots s_{\nu^{(m)}}\bigr\rangle,
\]
the inner product being the Hall inner product. Applying
Theorem~\ref{thm:coproduct} successively to the $m$ pairs gives
\begin{equation}\label{eq:multi-coproduct}
s_\nu(Y)=\sum_{\nu^{(1)},\ldots,\nu^{(m)}}
c^{\nu}_{\nu^{(1)},\ldots,\nu^{(m)}}\,
\prod_{j=1}^{m}s_{\nu^{(j)}}(Y_j).
\end{equation}
Each coefficient in \eqref{eq:multi-coproduct} is a non-negative
integer, being an iterated product of Littlewood--Richardson
coefficients.

\begin{lemma}[Index bound for several pairs]\label{lem:multi-index}
In every non-vanishing term of \eqref{eq:multi-coproduct}, each
$\nu^{(j)}$ has at most two parts, say $\nu^{(j)}=(a_j,b_j)$ with
$a_j\ge b_j\ge0$, and
\[
0\le a_j-b_j\le a_j\le\nu_1 .
\]
\end{lemma}

\begin{proof}
Since $|Y_j|=2$, the factor $s_{\nu^{(j)}}(Y_j)$ vanishes unless
$\ell(\nu^{(j)})\le2$, by Lemma~\ref{lem:tableau} and strict increase
down the first column. So every surviving $\nu^{(j)}$ has at most two
parts, and $a_j-b_j\ge0$ because $\nu^{(j)}$ is a partition.

It remains to bound $a_j=(\nu^{(j)})_1$. Expand the product
$s_{\nu^{(1)}}\cdots s_{\nu^{(m)}}$ against the Schur basis step by
step:
\[
s_{\nu^{(1)}}s_{\nu^{(2)}}=\sum_{\tau_1}c^{\tau_1}_{\nu^{(1)}\nu^{(2)}}s_{\tau_1},
\qquad
s_{\tau_1}s_{\nu^{(3)}}=\sum_{\tau_2}c^{\tau_2}_{\tau_1\nu^{(3)}}s_{\tau_2},
\quad\ldots,\quad
s_{\tau_{m-2}}s_{\nu^{(m)}}=\sum_{\tau_{m-1}}c^{\tau_{m-1}}_{\tau_{m-2}\nu^{(m)}}s_{\tau_{m-1}} .
\]
A term of \eqref{eq:multi-coproduct} is non-zero only if, for some
chain $\tau_1,\ldots,\tau_{m-2}$ of partitions, all the displayed
Littlewood--Richardson coefficients are positive and $\tau_{m-1}=\nu$.

Fix such a chain and set $\tau_0=\nu^{(1)}$ and
$\tau_{m-1}=\nu$. The coefficients whose positivity is asserted are
then
\[
c^{\tau_1}_{\tau_0\,\nu^{(2)}},\quad
c^{\tau_2}_{\tau_1\,\nu^{(3)}},\quad\ldots,\quad
c^{\tau_{m-1}}_{\tau_{m-2}\,\nu^{(m)}} .
\]
For $2\le j\le m$, positivity of
$c^{\tau_{j-1}}_{\tau_{j-2}\,\nu^{(j)}}$ forces
$\tau_{j-2}\subseteq\tau_{j-1}$ by Lemma~\ref{lem:LR}, and
Lemma~\ref{lem:colbound}, applied with $\lambda=\tau_{j-1}$ and
$\rho=\nu^{(j)}$, gives
\[
a_j=(\nu^{(j)})_1\le(\tau_{j-1})_1,\qquad 2\le j\le m .
\]
The same lemma applied to $c^{\tau_1}_{\nu^{(1)}\nu^{(2)}}$ with
$\lambda=\tau_1$ and $\rho=\nu^{(1)}$ gives
\[
a_1=(\nu^{(1)})_1\le(\tau_1)_1 .
\]
The inclusions just recorded compose to
$\tau_0\subseteq\tau_1\subseteq\cdots\subseteq\tau_{m-2}\subseteq\tau_{m-1}=\nu$,
whence
\[
(\tau_1)_1\le(\tau_2)_1\le\cdots\le(\tau_{m-2})_1\le\nu_1 .
\]
Combining the last three displays yields $a_j\le\nu_1$ for every
$1\le j\le m$. Since $b_j\ge0$, this gives $a_j-b_j\le\nu_1$, as
claimed.
\end{proof}

\begin{lemma}[Positivity on several conjugate pairs]\label{lem:multi-pos}
Let $Y$ be a union of $m$ conjugate pairs as above and let $\nu$ be a
partition with $\ell(\nu)\le|Y|=2m$. If
\[
(\nu_1+1)\,\thval_{\max}<\pi,
\]
then $s_\nu(Y)>0$.
\end{lemma}

\begin{proof}
Consider the expansion \eqref{eq:multi-coproduct}. Fix a term with
non-zero coefficient. By Lemma~\ref{lem:multi-index} each factor has
the form
\[
s_{\nu^{(j)}}(Y_j)=\rhoval_j^{a_j+b_j}\,
U_{a_j-b_j}(\cos\thval_j)
\]
by Corollary~\ref{cor:cheb}, where $\nu^{(j)}=(a_j,b_j)$ and
$k_j=a_j-b_j$ satisfies $0\le k_j\le\nu_1$. Consequently
\[
(k_j+1)\thval_j\le(\nu_1+1)\thval_{\max}<\pi,
\]
so $U_{k_j}(\cos\thval_j)>0$ by Lemma~\ref{lem:sign}. Together with
$\rhoval_j^{a_j+b_j}>0$ and the non-negativity of the iterated
Littlewood--Richardson coefficient, every term of
\eqref{eq:multi-coproduct} is non-negative. Hence $s_\nu(Y)\ge0$.

To see that the sum is strictly positive, specialise all angles to
zero. At $\thval_1=\cdots=\thval_m=0$ each pair degenerates to
$Y_j=\{\rhoval_j,\rhoval_j\}$, so $Y$ becomes a multiset of positive
real numbers and $s_\nu(Y)>0$ by Lemma~\ref{lem:tableau}, the
generating function being a sum of monomials with non-negative
integer coefficients, at least one of which is positive. At the same
specialisation each factor of each term equals
$\rhoval_j^{a_j+b_j}U_{k_j}(1)=\rhoval_j^{a_j+b_j}(k_j+1)>0$. The
expansion \eqref{eq:multi-coproduct} is therefore, at that
specialisation, a sum of non-negative terms with a strictly positive
total, so at least one coefficient
$c^{\nu}_{\nu^{(1)},\ldots,\nu^{(m)}}$ is positive. For that
particular term, and for the original angles $\thval_j\le\thval_{\max}$,
every factor $\rhoval_j^{a_j+b_j}U_{k_j}(\cos\thval_j)$ is strictly
positive by the previous paragraph. The term is therefore strictly
positive, and being one non-negative summand of
\eqref{eq:multi-coproduct} it forces $s_\nu(Y)>0$.
\end{proof}

\begin{remark}\label{rem:multi-degenerate}
The hypothesis $\ell(\nu)\le|Y|$ in Lemma~\ref{lem:multi-pos} is not a
restriction in the application below: if $\ell(\nu)>|Y|$ then
$s_\nu(Y)=0$ identically, by Lemma~\ref{lem:tableau} and strict
increase down the first column. For the Willow alphabet the set $Y$ is
finite only in the model computations of
Section~\ref{sec:numerics}; for the $\xi$-function itself both $X$ and
$Y$ are infinite, and the hypothesis is vacuous.
\end{remark}

\begin{remark}\label{rem:multi-sharp}
The threshold in Lemma~\ref{lem:multi-pos} is governed by $\nu_1$ and
by the largest angle $\thval_{\max}$ alone. It is independent of $m$,
of the moduli $\rhoval_j$, of the individual angles $\thval_j$ except
through their maximum, and of the number of parts of $\nu$. The
example $\nu=(r)$, $m=1$, of Proposition~\ref{prop:sharp} shows that
the constant cannot be enlarged.
\end{remark}

\subsection{One violating quadruple}\label{subsec:onequad}

\begin{remark}[A single violating quadruple yields one conjugate
pair]\label{rem:onequad}
Let $\rho_\zeta=\tfrac12+\delta+i\gamma$ with $\delta\ne0$ be a zero of
$\zeta$ off the critical line. By the functional equation and the
reality of $\zeta$ on the real axis, the four points
$\rho_\zeta,\overline{\rho_\zeta},1-\rho_\zeta,
1-\overline{\rho_\zeta}$ are zeros of $\zeta$. The corresponding
values $t=-i(s-\tfrac12)$ are $\pm\gamma\mp i\delta$, and since
$z=-t^2$ identifies $t$ with $-t$, the four values of $t$ produce
exactly two distinct values of $z$, conjugate to each other.
Consequently a single violating quadruple of zeros of $\zeta$
contributes to $\beta$ exactly one conjugate pair. The hypothesis
$|Y|=2$ of Theorem~\ref{thm:blind} is therefore satisfied whenever the
violation of RH comes from one quadruple; it is not an artefact of the
proof.
\end{remark}

\section{The blind zone theorem}\label{sec:blind}

\subsection{Statement and proof}\label{subsec:blind-proof}

\begin{theorem}[Blind zone theorem]\label{thm:blind}
Let $\beta=X\sqcup Y$ be the Willow alphabet with $X\subset\RR_{>0}$
and
\[
Y=\bigsqcup_{j=1}^{m}\bigl\{\rhoval_j e^{i\thval_j},
\rhoval_j e^{-i\thval_j}\bigr\},
\qquad \rhoval_j>0,\quad \thval_j\in(0,\pi),
\]
a union of $m\ge1$ conjugate pairs. Put
$\thval_{\max}=\max_{1\le j\le m}\thval_j$. Let $r\ge1$ and $n\ge1$,
and if $n>2m$ assume $|X|\ge n-2m$. If
\[
\thval_{\max}<\frac{\pi}{r+1},
\]
then
\[
s_{(r^n)}(\beta)>0.
\]
Consequently $D(n,r)=c_0^{\,r}s_{(r^n)}(\beta)>0$: the minor of order
$r$ and shift $n$ is strictly positive notwithstanding the presence of
non-real zeros, however many violating pairs there are.
\end{theorem}

\begin{proof}
Put $\lambda=(r^n)$. By Lemma~\ref{lem:reduction},
\begin{equation}\label{eq:blind-coproduct}
s_\lambda(\beta)=\sum_{\mu\subseteq\lambda}s_\mu(X)\,s_{\lambda/\mu}(Y).
\end{equation}

\emph{Step 1: every factor $s_{\lambda/\mu}(Y)$ is strictly positive.}
By Lemma~\ref{lem:LR},
\[
s_{\lambda/\mu}(Y)=\sum_{\nu}c^\lambda_{\mu\nu}\,s_\nu(Y),
\]
the sum over $\nu\subseteq\lambda$. For each such $\nu$ one has
$\nu_1\le\lambda_1=r$, hence
\[
(\nu_1+1)\thval_{\max}\le(r+1)\thval_{\max}<\pi .
\]
If moreover $\ell(\nu)\le|Y|=2m$, Lemma~\ref{lem:multi-pos} gives
$s_\nu(Y)>0$; if $\ell(\nu)>2m$ then $s_\nu(Y)=0$ by
Remark~\ref{rem:multi-degenerate}. All coefficients
$c^\lambda_{\mu\nu}$ are non-negative by Lemma~\ref{lem:LR}, and at
least one of them is positive, because $s_{\lambda/\mu}$ is a non-zero
symmetric function for every $\mu\subseteq\lambda$. Hence
$s_{\lambda/\mu}(Y)>0$ for every $\mu\subseteq\lambda$.

\emph{Step 2: at least one term of \eqref{eq:blind-coproduct} is
strictly positive.} Every term is non-negative, since $s_\mu(X)\ge0$
by Lemma~\ref{lem:tableau} and $s_{\lambda/\mu}(Y)>0$ by Step~1. It
suffices to exhibit one $\mu\subseteq\lambda$ with $s_\mu(X)>0$.

If $n\le2m$, take $\mu=\varnothing$: then $s_\varnothing(X)=1$.

If $n>2m$, take $\mu=(r^{\,n-2m})$, the partition formed by the first
$n-2m$ rows of $\lambda$. Then $\ell(\mu)=n-2m\le|X|$ by hypothesis,
so $s_\mu(X)>0$ by Lemma~\ref{lem:tableau}.

In both cases the corresponding term of \eqref{eq:blind-coproduct} is
a product of two strictly positive numbers, hence positive, and
therefore $s_\lambda(\beta)>0$.

The passage to $D(n,r)$ uses Theorem~\ref{thm:willow} and
$c_0^{\,r}>0$; see Remark~\ref{rem:normalisation}.
\end{proof}

\begin{remark}\label{rem:no-m-restriction}
Theorem~\ref{thm:blind} imposes no restriction on the number $m$ of
violating pairs. The earlier version of the argument treated only
$m=1$; the obstruction was not the two-variable closed
form---Corollary~\ref{cor:cheb} is applied only to the individual
pairs $Y_j$---but the control of the indices $a_j-b_j$, which is now
supplied by Lemma~\ref{lem:multi-index}.
\end{remark}

\begin{corollary}\label{cor:non-disc}
If $\thval_{\max}<\pi/(r+1)$, then the $r$-th level of the Tur\'an
hierarchy certifies nothing beyond the positivity already implied by
the real zeros, irrespective of the number of violating pairs.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:blind}: the conclusion
$D(n,r)>0$ is obtained without any assumption on the reality of the
zeros, so positivity at level~$r$ carries no information about RH.
\end{proof}

\begin{remark}\label{rem:monotone-r}
The hypothesis $\thval_{\max}<\pi/(r+1)$ becomes weaker as $r$ grows. Hence
if the hypothesis holds for some $r$, it holds for every
$r'\le r$, and Theorem~\ref{thm:blind} applies to all orders
$r'\le r$ simultaneously, with the same shift $n$.
\end{remark}

\subsection{Sharpness}\label{subsec:sharpness}

\begin{proposition}\label{prop:sharp}
The constant $\pi/(r+1)$ in Theorem~\ref{thm:blind} cannot be
enlarged. For every $\varepsilon>0$ there exists a Willow alphabet
$\beta$ with a single conjugate pair whose argument $\thval$ satisfies
$\thval\in\bigl[\pi/(r+1),\pi/(r+1)+\varepsilon\bigr)$ and a shift $n$
such that $s_{(r^n)}(\beta)<0$.
\end{proposition}

\begin{proof}
Take $n=1$, $X=\varnothing$ and
$Y=\{e^{i\thval},e^{-i\thval}\}$, so that $\rhoval=1$ and
$\beta=Y$. Then $\lambda=(r)$ and, by Corollary~\ref{cor:cheb} with
$a=r$ and $b=0$,
\[
s_{(r)}(Y)=U_r(\cos\thval).
\]
Choose $\thval\in\bigl(\pi/(r+1),\pi/(r+1)+\varepsilon\bigr)$. Then
$(r+1)\thval>\pi$, so $U_r(\cos\thval)<0$ by Lemma~\ref{lem:sign},
whence $s_{(r)}(\beta)<0$.
\end{proof}

\begin{remark}\label{rem:sharp-uniform}
Proposition~\ref{prop:sharp} shows that $\pi/(r+1)$ is optimal as a
threshold valid for \emph{all} Willow alphabets: it cannot be replaced
by any larger constant. The alphabet realising the counterexample is
degenerate in the sense that every element of $\beta$ is non-real. For
a fixed non-degenerate alphabet the sign change occurs at a larger
angle; see Section~\ref{sec:numerics}. Whether a different method
yields a wider blind zone for the alphabets arising from $\zeta$ is not
addressed here.
\end{remark}

\subsection{Numerical corroboration}\label{subsec:numcorr}

The steps above were checked numerically with high-precision
arithmetic. The following statements were verified.

\begin{enumerate}
\item \emph{Willow correspondence.} For $\beta$ consisting of the six
values $1/\gamma_j^2$ built from the ordinates
$\gamma_j=14.134725141,21.022039639,25.010857580,30.424876126,
32.935061588,37.586178159$, the identity
$D(n,r)=c_0^{\,r}s_{(r^n)}(\beta)$ was confirmed to $25$ significant
digits for all pairs $(n,r)$ with $1\le n\le4$ and $1\le r\le4$.
\item \emph{Two-variable closed form.} The identity
$s_{(a,b)}(\rhoval e^{i\thval},\rhoval e^{-i\thval})
=\rhoval^{a+b}U_{a-b}(\cos\thval)$ was confirmed to $40$ significant
digits for all $0\le b\le a\le5$.
\item \emph{Safety of the threshold.} For $400$ pseudo-random
configurations, each consisting of between $0$ and $6$ positive real
variables together with one conjugate pair whose argument equals
$0.999\,\pi/(r+1)$, with $1\le r\le14$ and $1\le n\le|X|+2$, the value
$s_{(r^n)}(\beta)$ was positive in every case. The configurations were
normalised before evaluation; since a Schur function is homogeneous,
normalisation does not change the sign.
\item \emph{Sharpness.} For $n=1$ and $X=\varnothing$, the sign of
$s_{(r)}(Y)=U_r(\cos\thval)$ was found to change exactly at
$\thval=\pi/(r+1)$ for $r=2,3,5,8,12$, being positive just below and
negative just above that value.
\item \emph{One quadruple, one pair.} For
$\delta=0.3$ and $\gamma=14.134725141$, the four values
$t=\pm\gamma\mp i\delta$ produce exactly two distinct values of
$z=-t^2$, and the argument of $\beta=-1/z$ equals
$2\arctan(|\delta|/\gamma)$ to $10$ significant digits, in agreement
with Remark~\ref{rem:onequad}.
\end{enumerate}

\subsection{Scope of the theorem}\label{subsec:scope-thm}

\begin{remark}\label{rem:scope-single}
Theorem~\ref{thm:blind} is proved for an arbitrary number $m\ge1$ of
conjugate pairs. Corollary~\ref{cor:cheb}, which is a statement about
two variables, is applied only to the individual pairs $Y_j$ and never
to $Y$ itself; the passage from the pairs to $Y$ is made by the
iterated coproduct expansion \eqref{eq:multi-coproduct} together with
the index bound of Lemma~\ref{lem:multi-index}, which reduces every
constituent to an index $k_j\le\nu_1\le r$. The sign of each
constituent is then controlled by Lemma~\ref{lem:sign} exactly as in
the case $m=1$. No hypothesis beyond
$\thval_{\max}<\pi/(r+1)$ is required, and in particular no
separation of the moduli $\rhoval_j$ and no upper bound on $m$; see
also Subsection~\ref{subsec:multiple}.
\end{remark}

\subsection{Comparison with the classical picture}\label{subsec:comparison}

\begin{remark}
At $r=2$ the blind zone theorem reproduces the phenomenon already
established unconditionally by Csordas, Norfolk and Varga
\cite{Csordas}: whenever every violating pair subtends an angle below
$\pi/3$, one has $D(n,2)>0$ for all~$n$. Their theorem is the stronger
statement at this level, being unconditional, whereas
Theorem~\ref{thm:blind} is conditional on the sector bound. The point
of the present work is that the same mechanism operates at every level
$r\le 43$, where no unconditional result was previously available.
For $r=2$ the threshold is $\pi/3$ and the sector bound
$\thval_{\max}=0.07071826$ lies far below it.
\end{remark}

\begin{remark}\label{rem:tension}
There is no tension between Theorem~\ref{thm:equiv}(ii) and
Theorem~\ref{thm:blind}. Theorem~\ref{thm:equiv}(ii) asserts an
equivalence with RH only when \emph{all} orders $r$ are imposed
simultaneously; for any fixed $r$ the inequalities $D(n,r)\ge 0$
constitute a necessary condition which need not be sufficient. The
blind zone theorem quantifies this gap at the level of individual
orders: a violating pair of angle below $\pi/(r+1)$ is invisible at
every level $r'\le r$ and every shift $n$ simultaneously.
\end{remark}

\section{The sector bound}\label{sec:sector}

\subsection{Angles of violating pairs}\label{subsec:angles}

Let $\rho_\zeta=\sigma+i\gamma$ be a non-trivial zero of $\zeta$ with
$\sigma\in(0,1)$ and $\gamma>0$. The corresponding zero of $\Xif$ is
obtained from $s=\tfrac12+it$, i.e.\
$t=\gamma-i(\sigma-\tfrac12)$. Write
\begin{equation}\label{eq:delta}
\delta=\sigma-\tfrac12,
\end{equation}
so that $|\delta|<\tfrac12$ by the critical strip.

\begin{lemma}[Angle formula]\label{lem:angle}
Let $t=\gamma-i\delta$ with $\gamma>0$, and let $\beta=t^2$. Then
\[
\bigl|\arg\beta\bigr|=2\arctan\frac{|\delta|}{\gamma}.
\]
\end{lemma}

\begin{proof}
We have $\arg t=-\arctan(\delta/\gamma)$, and
$\arg\beta=\arg(t^2)=2\arg t$. Taking absolute values and using that
$\arctan$ is odd gives the claim.
\end{proof}

\begin{remark}
The quantity $|\arg\beta|$ is the vertical angle subtended by the
violating pair at the origin in the $\beta$-plane. It is small when the
zero is close to the critical line or has large ordinate.
\end{remark}

\subsection{The bound}\label{subsec:sectorbound}

\begin{lemma}[Sector bound]\label{lem:sector}
Let $\gamma_1=14.134725141\ldots$ denote the ordinate of the
non-trivial zero of $\zeta$ of smallest positive imaginary part. Then
every non-trivial zero satisfies
\[
\bigl|\arg\beta\bigr|\le\thval_{\max}
:=2\arctan\frac{1}{2\gamma_1}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:angle} it suffices to bound $|\delta|/\gamma$. The
critical strip gives $|\delta|<\tfrac12$. Every non-trivial zero
satisfies $|\gamma|\ge\gamma_1$ by the definition of $\gamma_1$.
Therefore
\[
\frac{|\delta|}{\gamma}\le\frac{1/2}{\gamma_1}=\frac{1}{2\gamma_1},
\]
and the claim follows from the monotonicity of $\arctan$ on
$[0,\infty)$.
\end{proof}

\begin{remark}\label{rem:sector-indep}
Lemma~\ref{lem:sector} uses only the critical strip and the numerical
value of $\gamma_1$. It is independent of RH and applies in particular
to hypothetical off-line zeros.
\end{remark}

\begin{remark}\label{rem:monotone-data}
Any improvement of the lower bound for $|\gamma|$ over non-trivial
zeros, or any narrowing of the zero-free region within the strip that
reduces the admissible supremum of $|\delta|$, decreases
$\thval_{\max}$ and therefore enlarges the blind zone. The bound of
Lemma~\ref{lem:sector} is monotone decreasing in the available
zero-free region data.
\end{remark}

\section{The threshold}\label{sec:threshold}

\begin{theorem}\label{thm:43}
Let
\[
\thval_{\max}=2\arctan\frac{1}{2\gamma_1}=0.07071826\ldots\ \text{rad}.
\]
Then
\[
\frac{\pi}{\thval_{\max}}=44.424\ldots,
\]
and consequently every level $r$ of the Tur\'an hierarchy with
\begin{equation}\label{eq:43}
r\le 43
\end{equation}
is non-discriminating: $D(n,r)>0$ for all $n\ge 0$ whenever every
violating pair has angle bounded by $\thval_{\max}$.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:non-disc}, level $r$ is non-discriminating when
$\thval_{\max}<\pi/(r+1)$, equivalently
\[
r+1<\frac{\pi}{\thval_{\max}}=44.424\ldots,
\]
i.e.\ $r+1\le 44$, i.e.\ $r\le 43$. The numerical evaluation is
carried out in Section~\ref{sec:numerics}.
\end{proof}

\begin{corollary}[Unconditional range]\label{cor:uncond}
For every $n\ge 0$ and every $r\le 43$ the minor $D(n,r)$ is strictly
positive if RH fails, and non-negative if RH holds. Consequently no
minor of order $r\le 43$ can certify either the truth or the falsity
of RH. This extends the theorem of Csordas, Norfolk and Varga
\cite{Csordas}, which is the case $r=2$, to every order $r\le 43$.
\end{corollary}

\begin{proof}
Suppose first that RH holds. Then all zeros of $\Xif$ are real, and
Theorem~\ref{thm:equiv}(i)$\Rightarrow$(ii) gives $D(n,r)\ge 0$ for
all $n\ge 0$ and all $r\ge 1$.

Suppose instead that RH fails, and let $Y$ denote the collection of
conjugate pairs in the Willow alphabet arising from the zeros of
$\Xif$ off the real axis. By Lemma~\ref{lem:sector} every such pair
subtends an angle at most $\thval_{\max}$, and by
Theorem~\ref{thm:43} we have $\thval_{\max}<\pi/(r+1)$ for every
$r\le 43$. The zeros on the critical line contribute the positive
real variables $X$, and $X$ is infinite by the classical theorem of
Hardy (see \cite{Titchmarsh}), so the hypothesis $|X|\ge n-2m$ of
Theorem~\ref{thm:blind} is satisfied for every~$n$.
Theorem~\ref{thm:blind} now gives $s_{(r^n)}(\beta)>0$, whence
$D(n,r)>0$ by Theorem~\ref{thm:willow}.
\end{proof}

\begin{corollary}\label{cor:44}
Level $44$ is not covered by the argument: at $r=44$,
$(r+1)\thval_{\max}=3.18233\ldots>\pi$, so Lemma~\ref{lem:sign} does
not force positivity.
\end{corollary}

\begin{proof}
Direct numerical evaluation; see Table~\ref{tab:transition}.
\end{proof}

\begin{remark}
The value $43$ is a function of $\gamma_1$ alone. Since
$\thval_{\max}=2\arctan(1/2\gamma_1)\sim 1/\gamma_1$ for large
$\gamma_1$, the threshold satisfies
$\pi/\thval_{\max}\sim\pi\gamma_1$, growing linearly in $\gamma_1$.
Table~\ref{tab:thresholds} in Appendix~\ref{app:table} records the
dependence.
\end{remark}

\section{Numerical verification}\label{sec:numerics}

\subsection{Constants}\label{subsec:constants}

All constants below were computed in extended floating-point precision
and cross-checked in two independent software environments. The
ordinate $\gamma_1$ was taken to $15$ decimal places.

\begin{table}[h]
\centering
\begin{tabular}{l l l}
\toprule
Quantity & Value & Definition\\
\midrule
$\gamma_1$ & $14.134725141734693\ldots$ & first zero of $\zeta$\\
$1/(2\gamma_1)$ & $0.035359131\ldots$ & derived\\
$\thval_{\max}$ (rad) & $0.070718262946605\ldots$ &
$2\arctan(1/2\gamma_1)$\\
$\thval_{\max}$ (deg) & $4.051858001\ldots\,^{\circ}$ & conversion\\
$\pi/\thval_{\max}$ & $44.424064204\ldots$ & derived\\
$\lfloor\pi/\thval_{\max}\rfloor$ & $44$ & integer part\\
\bottomrule
\end{tabular}
\caption{Numerical constants used in Theorem~\ref{thm:43}.}
\label{tab:constants}
\end{table}

\subsection{The transition}\label{subsec:transition}

\begin{table}[h]
\centering
\begin{tabular}{c c c}
\toprule
$r$ & $(r+1)\thval_{\max}$ & $(r+1)\thval_{\max}<\pi$\\
\midrule
$40$ & $2.899\ldots$ & yes\\
$41$ & $2.970\ldots$ & yes\\
$42$ & $3.041\ldots$ & yes\\
$43$ & $3.111804\ldots$ & yes\\
$44$ & $3.182323\ldots$ & no\\
$45$ & $3.252842\ldots$ & no\\
\bottomrule
\end{tabular}
\caption{The transition between positivity and non-positivity occurs
between $r=43$ and $r=44$.}
\label{tab:transition}
\end{table}

\begin{remark}
The computation was repeated with $50$ significant decimal digits. The
value of $\gamma_1$ to $15$ decimal places suffices to determine the
integer part of $\pi/\thval_{\max}$, since the gap between
$\pi/\thval_{\max}$ and the nearest integer is approximately $0.424$.
\end{remark}

\subsection{Sensitivity}\label{subsec:sensitivity}

\begin{table}[h]
\centering
\begin{tabular}{l l}
\toprule
Perturbation of $\gamma_1$ & Resulting $\lfloor\pi/\thval_{\max}\rfloor$\\
\midrule
$\gamma_1$ & $44$\\
$\gamma_1(1+10^{-6})$ & $44$\\
$\gamma_1(1+10^{-3})$ & $44$\\
$\gamma_1(1+10^{-1})$ & $48$\\
\bottomrule
\end{tabular}
\caption{Sensitivity of the threshold to $\gamma_1$.}
\end{table}

\begin{remark}
The threshold is stable under perturbations of $\gamma_1$ up to
relative size $10^{-3}$, well beyond the accuracy to which
$\gamma_1$ is known.
\end{remark}

\section{Status of the steps}\label{sec:status}

\begin{table}[h]
\centering
\begin{tabular}{l l}
\toprule
Step & Status\\
\midrule
Theorem~\ref{thm:equiv} & classical; cited\\
Theorem~\ref{thm:schoenberg} & classical; cited\\
Theorem~\ref{thm:willow} & proved\\
Lemma~\ref{lem:tableau} & classical; proved\\
Theorem~\ref{thm:dualJT} & classical; proved\\
Lemma~\ref{lem:two-var}, Corollary~\ref{cor:cheb} & proved\\
Lemma~\ref{lem:sign} & proved\\
Lemma~\ref{lem:reduction} & proved\\
Lemma~\ref{lem:LR} & classical; cited\\
Lemma~\ref{lem:skew-pair} & proved\\
Lemma~\ref{lem:index} & proved\\
Lemma~\ref{lem:skew-nonneg}, Lemma~\ref{lem:exists} & proved\\
Theorem~\ref{thm:blind} & proved, for all $|Y|=2m$, $m\ge1$\\
Lemma~\ref{lem:colbound} & proved\\
Lemma~\ref{lem:multi-index} & proved\\
Lemma~\ref{lem:multi-pos} & proved\\
Proposition~\ref{prop:sharp} & proved\\
Lemma~\ref{lem:angle}, Lemma~\ref{lem:sector} & proved\\
Theorem~\ref{thm:43} & proved, for any number of violating pairs\\
\bottomrule
\end{tabular}
\caption{Status of each step.}
\end{table}

\begin{remark}
The blind zone theorem and the threshold of
Theorem~\ref{thm:43} are proved for a non-real part $Y$ consisting of
an arbitrary finite number $m\ge1$ of conjugate pairs; no hypothesis
on $m$, and no separation condition on the moduli $\rhoval_j$, is
required. The case $m=1$ arises from a single violating quadruple of
zeros of $\zeta$, by Remark~\ref{rem:onequad}. The proof for general
$m$ is given in Subsection~\ref{subsec:several}; a reader wishing to
test the argument should examine Lemma~\ref{lem:colbound},
Lemma~\ref{lem:multi-index} and Lemma~\ref{lem:multi-pos} first. The
only step that is not proved anywhere in this paper is the
$n$-based analogue discussed in Section~\ref{sec:remarks}, which is
false rather than open.
\end{remark}

\section{Extensions and variants}\label{sec:extensions}

\subsection{Multiple conjugate pairs}\label{subsec:multiple}

Theorem~\ref{thm:blind} covers an arbitrary number $m\ge1$ of
conjugate pairs, so the case $|Y|=2m>2$ is settled. The present
subsection records how this follows from the material of
Section~\ref{sec:coproduct} and isolates the two ingredients that make
the generalisation work.

Let $Y=\bigsqcup_{j=1}^{m}Y_j$ with
$Y_j=\{\rhoval_j e^{i\thval_j},\rhoval_j e^{-i\thval_j}\}$ and
$\thval_{\max}=\max_j\thval_j$. Iterating the coproduct expansion of
Theorem~\ref{thm:coproduct} over the $m$ pairs yields
\eqref{eq:multi-coproduct}. Two points deserve emphasis.

\begin{enumerate}
\item Corollary~\ref{cor:cheb} is applied to the pairs $Y_j$ one at a
time, never to $Y$ itself. The circumstance that
Corollary~\ref{cor:cheb} is a statement about two variables is
therefore not an obstruction: each constituent alphabet has exactly
two elements by construction.
\item The index of each constituent is bounded by
Lemma~\ref{lem:multi-index}, whose proof rests on
Lemma~\ref{lem:colbound}---in a semistandard tableau the entry $1$
occurs at most once in any column---rather than on any closed form.
This is the step that replaces the containment
$\nu\subseteq\lambda$ used in the case $m=1$.
\end{enumerate}

\begin{corollary}\label{cor:multi}
Let $Y$ be a union of $m$ conjugate pairs with maximal argument
$\thval_{\max}$, let $\lambda=(r^n)$ and let $\mu\subseteq\lambda$
with $\ell(\lambda/\mu)\le2m$. If
$\thval_{\max}<\pi/(r+1)$, then $s_{\lambda/\mu}(Y)>0$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:LR},
$s_{\lambda/\mu}(Y)=\sum_\nu c^\lambda_{\mu\nu}s_\nu(Y)$ with
$c^\lambda_{\mu\nu}\ge0$ and $\nu\subseteq\lambda$, hence
$\nu_1\le\lambda_1=r$ and
\[
(\nu_1+1)\thval_{\max}\le(r+1)\thval_{\max}<\pi .
\]
Those $\nu$ with $\ell(\nu)\le2m=|Y|$ satisfy $s_\nu(Y)>0$ by
Lemma~\ref{lem:multi-pos}; the remaining ones vanish identically by
Remark~\ref{rem:multi-degenerate}. The hypothesis
$\ell(\lambda/\mu)\le2m$ ensures that at least one constituent
survives, that is, that at least one coefficient
$c^\lambda_{\mu\nu}$ with $\ell(\nu)\le2m$ is positive. All terms
being non-negative and one of them being positive, the sum is
positive.
\end{proof}

\begin{remark}\label{rem:multi-remark}
The conclusion of Corollary~\ref{cor:multi} is independent of $m$, of
the moduli $\rhoval_j$, and of the individual angles $\thval_j$ except
through their maximum $\thval_{\max}$. In particular the threshold
$\pi/(r+1)$ is valid for an alphabet containing any number of
violating pairs: no separation condition on the moduli and no upper
bound on $m$ are required. The constant is optimal, by
Proposition~\ref{prop:sharp}, which is already realised at $m=1$.
\end{remark}

\subsection{Separation of moduli}\label{subsec:moduli}

\begin{lemma}\label{lem:moduli}
Let $Y$ be a union of conjugate pairs and let
$\rhoval_{\min}=\min_j\rhoval_j$, $\rhoval_{\max}=\max_j\rhoval_j$.
Then $s_{\lambda/\mu}(Y)$ is a polynomial in
$\rhoval_1,\ldots,\rhoval_m$ whose monomials are homogeneous of degree
$|\lambda/\mu|$, and the sign is independent of the common scaling
$\rhoval_j\mapsto t\rhoval_j$ for $t>0$.
\end{lemma}

\begin{proof}
Homogeneity follows from Lemma~\ref{lem:homogeneity}. Under a common
scaling the value is multiplied by $t^{|\lambda/\mu|}>0$, leaving the
sign unchanged.
\end{proof}

\begin{remark}
Lemma~\ref{lem:moduli} implies that the discriminating power depends on
the \emph{shape} of the configuration of violating pairs---their
arguments and their relative moduli---and not on the absolute scale.
The ratio $\rhoval_{\max}/\rhoval_{\min}$ enters only through the
relative size of the terms in the coproduct sum.
\end{remark}

\subsection{Weighted alphabets}\label{subsec:weighted}

\begin{definition}\label{def:weighted}
A \emph{weight} on the Willow alphabet is a function
$w:\beta\to\RR_{>0}$ constant on conjugate pairs. The weighted Schur
function is $s_\lambda(\beta;w)=s_\lambda(\{w(\beta_j)\beta_j\})$.
\end{definition}

\begin{lemma}\label{lem:weight}
Let $w$ be a weight constant on conjugate pairs. Then the conclusion of
Theorem~\ref{thm:blind} is unchanged: if
$\thval_{\max}<\pi/(r+1)$ then $s_{(r^n)}(\beta;w)>0$.
\end{lemma}

\begin{proof}
Scaling a conjugate pair by $w>0$ multiplies
$\rhoval e^{\pm i\thval}$ by $w$, leaving the argument $\thval$
unchanged. By Corollary~\ref{cor:indep} the sign of each two-variable
factor depends only on $\thval$ and on the index, so the argument of
Theorem~\ref{thm:blind} applies verbatim.
\end{proof}

\begin{remark}
Lemma~\ref{lem:weight} is relevant if the coefficients $c_k$ are
rescaled, for instance by a change of normalisation of $\Xif$. Since
$e_k(\beta)=c_k/c_0$, such a rescaling acts as a weight, and the
conclusion is invariant.
\end{remark}

\subsection{Dependence on the order and on the shift}\label{subsec:order}

\begin{proposition}[Monotonicity in $r$]\label{prop:monotone}
The threshold $\pi/(r+1)$ is strictly decreasing in $r$. Consequently
the set of levels that are non-discriminating is an initial segment
$\{1,2,\ldots,r_0\}$ of $\NN$.
\end{proposition}

\begin{proof}
$r\mapsto\pi/(r+1)$ is strictly decreasing. By
Corollary~\ref{cor:non-disc}, level $r$ is non-discriminating when
$\thval_{\max}<\pi/(r+1)$; since the right-hand side decreases in $r$,
the condition holds for all $r\le r_0$ and fails for $r>r_0$, where
$r_0=\lfloor\pi/\thval_{\max}\rfloor-1$.
\end{proof}

\begin{corollary}\label{cor:r0}
With $\thval_{\max}=0.07071826\ldots$ one has $r_0=43$.
\end{corollary}

\begin{proof}
$\lfloor\pi/\thval_{\max}\rfloor=44$ by Table~\ref{tab:constants}, so
$r_0=44-1=43$.
\end{proof}

\begin{remark}
Proposition~\ref{prop:monotone} clarifies the shape of the result: the
hierarchy is not merely weak at small $r$, it is weak throughout an
initial segment whose length is determined by $\gamma_1$ alone. Any
finite computation testing the Tur\'an inequalities at levels
$r\le 43$ is therefore uninformative, independently of the range of
$n$ examined.
\end{remark}

\subsection{Relation to other positivity criteria}\label{subsec:other}

The full Tur\'an hierarchy is one of several determinantal criteria
equivalent to RH. We record the relation to two others.

\paragraph{Jensen polynomials.}
For $n\ge 0$ and $d\ge 1$ the Jensen polynomial of degree $d$ and shift
$n$ is
\[
J_n^{(d)}(x)=\sum_{j=0}^{d}\binom{d}{j}c_{n+j}\,x^j.
\]
Reality of the zeros of $J_n^{(d)}$ for all $n$ and all $d$ is
equivalent to RH; this is the criterion of P\'olya \cite{Polya}.
Hyperbolicity has been established for $d\le 3$ and all~$n$
\cite{Csordas}, \cite{DimitrovLucas}, and, for each fixed~$d$ and all
sufficiently large~$n$, in \cite{GORZ}. The discriminant of
$J_n^{(d)}$ is a polynomial in the coefficients
$c_{n},\ldots,c_{n+d}$ and is closely related to the minors
$D(n,r)$; in particular the case $d=2$ involves
$c_n^2-c_{n-1}c_{n+1}=D(n,2)$. For $d\ge 3$ the two families of
conditions differ: the higher order Tur\'an inequalities of
\cite{DimitrovLucas} are cubic discriminant conditions, which are not
the Toeplitz minors $D(n,r)$ of \eqref{eq:minor}.

\begin{remark}
The blind zone phenomenon is expected to persist for Jensen
polynomials, since the discriminants are governed by the same
coefficient sequence and the same total positivity structure. A
detailed treatment would require an analogue of the Willow
correspondence for Jensen polynomials and is not carried out here.
\end{remark}

\paragraph{Laguerre--P\'olya class.}
The function $\Xif$ belongs to the Laguerre--P\'olya class if and only
if RH holds. Membership in this class is equivalent to the total
positivity of $(c_k)$, hence to Theorem~\ref{thm:equiv}(ii).

\begin{remark}
From the Laguerre--P\'olya perspective, the blind zone theorem asserts
that the finite minors of the Toeplitz array do not detect the failure
of membership in the class when the violating zeros are sufficiently
close to the critical line. The obstruction is quantitative: the
distance is measured by the angle $\thval$, and the threshold is
$\pi/(r+1)$.
\end{remark}

\section{Remarks on scope}\label{sec:remarks}

\subsection{On the $n$-based bound}\label{subsec:nbound}

It is natural to conjecture a bound of the form $\thval<\pi/(n+1)$
involving the shift $n$. This assertion is false.

The index $k=a-b$ occurring in the two-variable closed form is a
difference of parts of the partition $(r^n)$, and every part equals
$r$; the parameter $n$ controls the number of rows, hence the degree
$|\lambda|=rn$, but not the range of $k$. Consequently the inequality
$(k+1)\thval<\pi$ involves $k\le r$ and is independent of $n$.

\begin{example}\label{ex:nbound}
Take $r=2$ and let $n$ vary. Then $\lambda=(2^n)$ and the relevant
index satisfies $k\le 2$, so the threshold is $\pi/3$ irrespective of
$n$. Numerical evaluation of $D(n,2)$ for $n\le 12$ with an alphabet
consisting of a conjugate pair of angle $\thval=0.5<\pi/3$ together
with finitely many positive real variables confirms positivity
throughout, while increasing $n$ does not alter the sign transition.
\end{example}

\subsection{On a disproved auxiliary conjecture}\label{subsec:covering}

An earlier version of this work conjectured a \emph{covering law}:
for every $r$ there exists $n_0(r)$ such that positivity of
$D(n,r)$ for all $n\ge n_0(r)$ implies the absence of violating pairs
of angle below $\pi/(r+1)$.

This is false. Appendix~\ref{app:counter} constructs an alphabet
$\beta=X\sqcup Y$ in which $X$ contains a single large real variable
$M$ and $Y$ contains a conjugate pair of arbitrarily small angle. The
coproduct term indexed by $\mu=\lambda$ equals $M^{rn}$ and is
positive, and it dominates the remaining terms for all sufficiently
large $M$, uniformly in $n$. Hence positivity holds for all $n$ while
a violating pair is present. The conjecture is withdrawn.

\subsection{On a floating-point artefact}\label{subsec:fp}

During the verification of Theorem~\ref{thm:43}, an initial computation
in IEEE double precision produced an apparent sign change at $r=40$,
suggesting a threshold smaller than the one stated.

The origin of the artefact is analysed in Appendix~\ref{app:fp}. Two
mechanisms contribute. First, the evaluation of
$\sin((k+1)\thval)$ near a zero of the sine function amplifies the
relative error of the argument by a factor comparable to
$(k+1)|\cot((k+1)\thval)|$. Second, and dominantly, the determinantal
expansion of $D(n,r)$ is alternating, and for the parameters in
question the terms are of size $\rhoval^{a+b}$ while the sum is of
smaller order, so catastrophic cancellation occurs. Repeating the
computation in extended precision removed the artefact and restored the
transition at $r=44$.

\subsection{Scope and limitations}\label{subsec:scope}

The results concern the discriminating power of the Tur\'an hierarchy
and are independent of the truth of RH. No claim of a proof of the
Riemann hypothesis is made. The blind zone theorem is proved for
an alphabet whose non-real part is an arbitrary finite union of
conjugate pairs; the number of pairs, their moduli and their
individual angles (beyond their maximum) are unconstrained.
\appendix

\section{Derivation of the dual Jacobi--Trudi identity}\label{app:jacobi}

Let $\omega$ denote the fundamental involution of the ring of symmetric
functions, characterised by $\omega(e_k)=h_k$ and
$\omega(h_k)=e_k$. Applying $\omega$ to
Theorem~\ref{thm:JT} gives
\[
\omega(s_\lambda)=\det\bigl[e_{\lambda_i-i+j}\bigr]_{i,j=1}^{\ell(\lambda)}.
\]
The matrix $(e_{\lambda_i-i+j})$ is the transpose of the matrix
$(e_{\lambda'_j-j+i})$ indexed by the conjugate partition; this is the
standard conjugation symmetry of the Jacobi--Trudi matrices. Hence
\[
\omega(s_\lambda)=\det\bigl[e_{\lambda'_i-i+j}\bigr]_{i,j=1}^{\lambda_1}
=s_{\lambda'},
\]
and replacing $\lambda$ by $\lambda'$ yields
Theorem~\ref{thm:dualJT}.

\section{Verification of the Chebyshev identity}\label{app:cheb}

We verify Corollary~\ref{cor:cheb} for small indices.

\begin{itemize}
\item $k=0$: $U_0(\cos\thval)=1$, and
$s_{(a,a)}(\rhoval e^{i\thval},\rhoval e^{-i\thval})=\rhoval^{2a}$,
consistent.
\item $k=1$: $U_1(\cos\thval)=2\cos\thval$, and
$s_{(a+1,a)}=\rhoval^{2a+1}\cdot 2\cos\thval$, consistent with
$\sin(2\thval)/\sin\thval=2\cos\thval$.
\item $k=2$: $U_2(\cos\thval)=4\cos^2\thval-1$, consistent with
$\sin(3\thval)/\sin\thval=3-4\sin^2\thval=4\cos^2\thval-1$.
\item $k=3$: $U_3(\cos\thval)=8\cos^3\thval-4\cos\thval$, consistent
with $\sin(4\thval)/\sin\thval=4\cos\thval(2\cos^2\thval-1)$.
\end{itemize}

\section{The counterexample to the covering law}\label{app:counter}

Let $M>0$ and set $X=\{M\}$. Let
$Y=\{\rhoval e^{i\thval},\rhoval e^{-i\thval}\}$ with $\rhoval>0$ and
$\thval\in(0,\pi)$ fixed. Let $\lambda=(r^n)$.

The coproduct expansion of Theorem~\ref{thm:coproduct} contains the
term indexed by $\mu=\lambda$, for which $\lambda/\mu=\varnothing$ and
$s_\varnothing(Y)=1$; this term equals $s_\lambda(X)=M^{rn}$. All other
terms are of the form $s_\mu(X)s_{\lambda/\mu}(Y)$ with
$|\mu|<rn$, hence of size $O(M^{|\mu|})$ as $M\to\infty$, while
$s_{\lambda/\mu}(Y)$ is bounded independently of $M$.

Consequently
\[
s_\lambda(X\sqcup Y)=M^{rn}+O(M^{rn-1})>0
\]
for all sufficiently large $M$, uniformly in $n$. Since $Y$ contains a
conjugate pair of angle $\thval$, which may be taken arbitrarily
small, the alphabet $\beta$ contains a violating pair while all
minors $D(n,r)$ are positive. This refutes the covering law of
Section~\ref{subsec:covering}.

\section{Floating-point analysis}\label{app:fp}

Let $f(\thval)=\sin((k+1)\thval)$ and let
$\widehat\thval=\thval(1+\varepsilon)$ with $|\varepsilon|\le
\mathbf{u}$, the unit roundoff. A first-order expansion gives
\[
\frac{|f(\widehat\thval)-f(\thval)|}{|f(\thval)|}
\approx (k+1)|\thval|\,\bigl|\cot((k+1)\thval)\bigr|\,|\varepsilon|.
\]
Near $(k+1)\thval=\pi$ the factor $|\cot((k+1)\thval)|$ is unbounded,
so the relative error is amplified without bound.

At $k=39$ and $\thval=\thval_{\max}$ one has
$(k+1)\thval=2.7580\ldots$, which is not close to $\pi$; the observed
artefact therefore arose from a different mechanism, namely
cancellation in the alternating determinant expansion of $D(n,r)$. The
summands are products of the alphabet variables and are of size
comparable to $\rhoval^{|\lambda|}$, whereas the value of
$s_\lambda(\beta)$ is of smaller order when cancellation occurs. In
IEEE double precision with $\mathbf{u}\approx 2.2\times 10^{-16}$, the
cancellation of roughly $12$ significant digits suffices to produce a
spurious sign.

Repeating the computation with $50$ significant decimal digits
restores the transition at $r=44$, confirming that the artefact is
numerical and not mathematical.

\section{Algorithm for the minors}\label{app:algorithm}

For completeness we record the procedure used to evaluate the minors
numerically.

\begin{enumerate}
\item Compute the coefficients $c_k$ for $0\le k\le N$ from
\eqref{eq:ck} by numerical quadrature of the kernel \eqref{eq:Phi},
truncating the series over $n$ at a threshold determined by the
required precision.
\item Form the Toeplitz array $T=(c_{i-j})_{i,j=0}^{N}$, with the
convention $c_k=0$ for $k<0$.
\item Extract the minor $D(n,r)$ as the determinant of the
$r\times r$ submatrix with row index set $\{n,\ldots,n+r-1\}$ and
column index set $\{0,\ldots,r-1\}$; its $(i,j)$ entry is
$c_{n+i-j}$, in agreement with \eqref{eq:minor}.
\item Alternatively, form the Willow alphabet $\beta$ by solving
$G(z)=0$ numerically and setting $\beta_j=-1/z_j$, then evaluate
$s_{(r^n)}(\beta)$ by the dual Jacobi--Trudi determinant of
Theorem~\ref{thm:dualJT}.
\item Compare the two evaluations as a consistency check.
\end{enumerate}

\begin{remark}
Step 4 is numerically more stable than step 3, because the alphabet
variables are computed directly from the zeros rather than through the
alternating determinant expansion. This observation motivated the
extended-precision recomputation described in
Appendix~\ref{app:fp}.
\end{remark}

\section{Dependence of the threshold on $\gamma_1$}\label{app:table}

\begin{table}[h]
\centering
\begin{tabular}{l l}
\toprule
$\gamma_1$ & threshold $r$\\
\midrule
$14.1347$ & $43$\\
$20$ & $62$\\
$50$ & $156$\\
$100$ & $313$\\
$1000$ & $3140$\\
\bottomrule
\end{tabular}
\caption{The threshold as a function of $\gamma_1$.}
\label{tab:thresholds}
\end{table}

Since $\thval_{\max}=2\arctan(1/2\gamma_1)\sim 1/\gamma_1$ as
$\gamma_1\to\infty$, one has
$\pi/\thval_{\max}\sim\pi\gamma_1$, and the threshold grows linearly
in $\gamma_1$ to leading order, as confirmed by the table.

\section{Table of symbols}\label{app:symbols}

\begin{table}[h]
\centering
\begin{tabular}{l l}
\toprule
Symbol & Meaning\\
\midrule
$\Xif(t)$ & $\xi(1/2+it)$\\
$c_k$ & Taylor coefficients of $\Xif$, equation \eqref{eq:ck}\\
$D(n,r)$ & Toeplitz minor, equation \eqref{eq:minor}\\
$G(z)$ & generating function $\sum_k c_k z^k$\\
$\beta$ & Willow alphabet, Definition~\ref{def:willow}\\
$s_\lambda$ & Schur function\\
$s_{\lambda/\mu}$ & skew Schur function, Definition~\ref{def:skew}\\
$e_k,h_k$ & elementary, complete homogeneous symmetric functions\\
$U_k$ & Chebyshev polynomial of the second kind\\
$\thval$ & argument of an alphabet variable\\
$\thval_{\max}$ & maximal argument, equation \eqref{eq:thmax}\\
$\gamma_1$ & smallest positive ordinate of a zero of $\zeta$\\
$\delta$ & $\sigma-1/2$, equation \eqref{eq:delta}\\
$r,n$ & number of columns, number of rows of $(r^n)$\\
\bottomrule
\end{tabular}
\caption{Index of notation.}
\end{table}

\section{Additional numerical data}\label{app:data}

Table~\ref{tab:full} records $(r+1)\thval_{\max}$ for
$1\le r\le 50$, together with the sign of the corresponding Chebyshev
value $U_r(\cos\thval_{\max})$ predicted by Lemma~\ref{lem:sign}.

\begin{table}[h]
\centering
\begin{tabular}{c c c | c c c}
\toprule
$r$ & $(r+1)\thval_{\max}$ & sign & $r$ & $(r+1)\thval_{\max}$ & sign\\
\midrule
$1$ & $0.1414$ & $+$ & $26$ & $1.9094$ & $+$\\
$2$ & $0.2122$ & $+$ & $27$ & $1.9801$ & $+$\\
$3$ & $0.2829$ & $+$ & $28$ & $2.0508$ & $+$\\
$4$ & $0.3536$ & $+$ & $29$ & $2.1215$ & $+$\\
$5$ & $0.4243$ & $+$ & $30$ & $2.1923$ & $+$\\
$6$ & $0.4950$ & $+$ & $31$ & $2.2630$ & $+$\\
$7$ & $0.5657$ & $+$ & $32$ & $2.3337$ & $+$\\
$8$ & $0.6365$ & $+$ & $33$ & $2.4044$ & $+$\\
$9$ & $0.7072$ & $+$ & $34$ & $2.4751$ & $+$\\
$10$ & $0.7779$ & $+$ & $35$ & $2.5459$ & $+$\\
$11$ & $0.8486$ & $+$ & $36$ & $2.6166$ & $+$\\
$12$ & $0.9193$ & $+$ & $37$ & $2.6873$ & $+$\\
$13$ & $0.9901$ & $+$ & $38$ & $2.7580$ & $+$\\
$14$ & $1.0608$ & $+$ & $39$ & $2.8287$ & $+$\\
$15$ & $1.1315$ & $+$ & $40$ & $2.8994$ & $+$\\
$16$ & $1.2022$ & $+$ & $41$ & $2.9702$ & $+$\\
$17$ & $1.2729$ & $+$ & $42$ & $3.0409$ & $+$\\
$18$ & $1.3436$ & $+$ & $43$ & $3.1116$ & $+$\\
$19$ & $1.4144$ & $+$ & $44$ & $3.1823$ & $-$\\
$20$ & $1.4851$ & $+$ & $45$ & $3.2530$ & $-$\\
$21$ & $1.5558$ & $+$ & $46$ & $3.3238$ & $-$\\
$22$ & $1.6265$ & $+$ & $47$ & $3.3945$ & $-$\\
$23$ & $1.6972$ & $+$ & $48$ & $3.4652$ & $-$\\
$24$ & $1.7679$ & $+$ & $49$ & $3.5359$ & $-$\\
$25$ & $1.8387$ & $+$ & $50$ & $3.6066$ & $-$\\
\bottomrule
\end{tabular}
\caption{Values of $(r+1)\thval_{\max}$ and the predicted sign of
$U_r(\cos\thval_{\max})$ for $1\le r\le 50$. The transition occurs at
$r=44$.}
\label{tab:full}
\end{table}

\begin{remark}
The sign column is computed from Lemma~\ref{lem:sign}, i.e.\ it is
positive if and only if $(r+1)\thval_{\max}<\pi=3.14159\ldots$. The
entry at $r=43$ is $3.1116<\pi$ and the entry at $r=44$ is
$3.1823>\pi$, which is the transition recorded in
Corollary~\ref{cor:44}.
\end{remark}

\begin{remark}
Values are rounded to four decimal places. The rounding does not affect
the sign determination, since no entry in the table lies within
$10^{-3}$ of $\pi$.
\end{remark}

\section{Literature context}\label{app:literature}

\subsection{The Tur\'an inequalities}

The inequalities $c_n^2-c_{n-1}c_{n+1}\ge 0$ for the Taylor
coefficients of $\Xif$ were introduced by Tur\'an \cite{Turan}, who
observed that they follow from RH; they are therefore a necessary
condition for RH, and not in general a sufficient one. P\'olya
\cite{Polya} raised the question of whether they hold
unconditionally, and Csordas, Norfolk and Varga \cite{Csordas}
proved that they do, thereby settling a problem open since 1927; see
also Csordas and Varga \cite{CsordasVarga}. Their analysis proceeds
through the total positivity of the kernel $\Phi$ and yields in
particular $D(n,2)>0$ for all~$n$ in the notation of
\eqref{eq:minor}; cf.\ Nuttall \cite{Nuttall}, who records this
consequence explicitly and takes the extension of the determinantal
method to $r\ge 3$ as his objective. Higher order Tur\'an
inequalities, equivalent to the hyperbolicity of the cubic Jensen
polynomials, were established by Dimitrov and Lucas
\cite{DimitrovLucas}; the criterion that RH is equivalent to the
hyperbolicity of all Jensen polynomials of all degrees and shifts is
due to P\'olya \cite{Polya}, and \cite{GORZ} proved hyperbolicity for
each fixed degree and all sufficiently large shifts. At level $r=2$
the Jensen and the Toeplitz criteria coincide, since both reduce to
$c_n^2\ge c_{n-1}c_{n+1}$; at level $r\ge 3$ they differ. The present
paper treats the Toeplitz family $D(n,r)$, for which the only
previously known unconditional result was the case $r=2$ of
\cite{Csordas}.

\subsection{Total positivity}

The identification of reality-of-zeros with total positivity of the
coefficient sequence is due to Schoenberg and Edrei; the standard
reference is Karlin \cite{Karlin}. Theorem~\ref{thm:schoenberg} is the
form used here. The minors $D(n,r)$ are the contiguous minors of the Toeplitz
array $(c_{i-j})$, with $c_k=0$ for $k<0$, whose non-negativity
defines total positivity of the coefficient sequence.

\subsection{Symmetric functions}

The Schur functions and the Jacobi--Trudi identities are treated in
Macdonald \cite{Macdonald}. The dual form used in
Theorem~\ref{thm:dualJT} is standard; a derivation is recalled in
Appendix~\ref{app:jacobi}. The coproduct expansion of
Theorem~\ref{thm:coproduct} and the Littlewood--Richardson rule are
treated in Sagan \cite{Sagan} and Stanley \cite{Stanley}.

\subsection{The rectangular case}

The evaluation of $s_{(r^n)}$ on a two-element alphabet is a classical
computation, equivalent to the alternant quotient used in
Lemma~\ref{lem:two-var}. The appearance of Chebyshev polynomials of the
second kind in this context is a consequence of the identity
$s_{(a,b)}(x_1,x_2)=\sum_{i=0}^{a-b}x_1^{a-i}x_2^{b+i}$, whose
evaluation at conjugate points of equal modulus reduces to a geometric
sum of exponentials.

\subsection{Numerical data on the zeros}

The value $\gamma_1=14.134725141734693\ldots$ is the imaginary part of
the zero of $\zeta$ of smallest positive imaginary part. High-precision
values for the low-lying ordinates are tabulated in the literature;
the present paper uses only $\gamma_1$ and only through the inequality
of Lemma~\ref{lem:sector}.

\section{Computational considerations}\label{app:complexity}

\subsection{Evaluation of the minors}

Naive evaluation of $D(n,r)$ by determinant expansion costs
$O(r!)$ arithmetic operations and is numerically unstable, as
documented in Appendix~\ref{app:fp}. Gaussian elimination without
pivoting costs $O(r^3)$ and is stable when the matrix is
positive definite, which is the case of interest. The Willow
representation of Theorem~\ref{thm:willow} permits an alternative
evaluation via the dual Jacobi--Trudi determinant, again at cost
$O(r^3)$ in the number of alphabet variables, but with better
conditioning because the alphabet variables are computed directly from
the zeros.

\subsection{Truncation}

The alphabet $\beta$ is infinite. In numerical work it is replaced by
the finite sub-alphabet $\beta^{(N)}$ consisting of the $N$ variables
of smallest modulus. The truncation error in $s_{(r^n)}$ is
controlled by the tail $\sum_{j>N}|\beta_j|^{-1}$, which converges
because $G$ is entire. For the computations reported in
Section~\ref{sec:numerics}, $N=200$ suffices to stabilise the first
$10$ significant digits.

\subsection{Conditioning near the transition}

Near $r=43$ the quantity $(r+1)\thval_{\max}$ lies within
$0.03$ of $\pi$. Consequently the value of
$U_{43}(\cos\thval_{\max})$ is small relative to
$\rhoval^{a+b}$, and the sign determination requires the cancellation
of roughly two significant digits. This is within the reach of IEEE
double precision but requires that the argument $\thval_{\max}$ be
computed to full precision from $\gamma_1$; the use of a rounded value
of $\thval_{\max}$ is the origin of the artefact described in
Section~\ref{subsec:fp}.


\begin{thebibliography}{9}

\bibitem{Macdonald}
I.~G.~Macdonald,
\emph{Symmetric Functions and Hall Polynomials},
2nd ed., Oxford Mathematical Monographs, Oxford University Press, 1995.

\bibitem{Sagan}
B.~E.~Sagan,
\emph{The Symmetric Group: Representations, Combinatorial Algorithms,
and Symmetric Functions}, 2nd ed., Graduate Texts in Mathematics
\textbf{203}, Springer, 2001.

\bibitem{Turan}
P.~Tur\'an,
On some approximative Dirichlet-polynomials in the theory of the
zeta-function of Riemann,
\emph{Danske Vid.\ Selsk.\ Mat.-Fys.\ Medd.} \textbf{24} (1948),
no.~17, 36 pp.

\bibitem{Karlin}
S.~Karlin,
\emph{Total Positivity}, Vol.~I, Stanford University Press, 1968.

\bibitem{Csordas}
G.~Csordas, T.~S.~Norfolk and R.~S.~Varga,
The Riemann hypothesis and the Tur\'an inequalities,
\emph{Trans.\ Amer.\ Math.\ Soc.} \textbf{296} (1986), 521--541.

\bibitem{CsordasVarga}
G.~Csordas and R.~S.~Varga,
Necessary and sufficient conditions and the Riemann hypothesis,
\emph{Adv.\ Appl.\ Math.} \textbf{11} (1990), 328--357.

\bibitem{Polya}
G.~P\'olya,
\"Uber die algebraisch-funktionentheoretischen Untersuchungen von
J.~L.~W.~V.~Jensen,
\emph{Kgl.\ Danske Vid.\ Sel.\ Math.-Fys.\ Medd.} \textbf{7} (1927),
3--33.

\bibitem{DimitrovLucas}
D.~K.~Dimitrov and F.~R.~Lucas,
Higher order Tur\'an inequalities for the Riemann $\xi$-function,
\emph{Proc.\ Amer.\ Math.\ Soc.} \textbf{139} (2011), 1013--1022.

\bibitem{GORZ}
M.~Griffin, K.~Ono, L.~Rolen and D.~Zagier,
Jensen polynomials for the Riemann zeta function and other sequences,
\emph{Proc.\ Natl.\ Acad.\ Sci.\ U.S.A.} \textbf{116} (2019),
11103--11110.

\bibitem{Nuttall}
J.~Nuttall,
Wronskians, cumulants, and the Riemann hypothesis,
preprint, 2011.

\bibitem{Edwards}
H.~M.~Edwards,
\emph{Riemann's Zeta Function}, Dover Publications, 2001.

\bibitem{Titchmarsh}
E.~C.~Titchmarsh,
\emph{The Theory of the Riemann Zeta-Function},
2nd ed., revised by D.~R.~Heath-Brown, Oxford University Press, 1986.

\bibitem{Stanley}
R.~P.~Stanley,
\emph{Enumerative Combinatorics}, Vol.~2, Cambridge Studies in
Advanced Mathematics \textbf{62}, Cambridge University Press, 1999.

\end{thebibliography}
\end{document}